\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\usepackage{etoolbox,tikz}
\pretocmd{\part}{\clearpage}{}{}
\hypersetup{pdftitle={The conformal limit, residual entropy, chaos and macroscopic thermalization in Majorana SYK},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathbf 1}
\allowdisplaybreaks[2]
\title{The conformal limit, residual entropy, chaos and\\ macroscopic thermalization in Majorana SYK}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study two orders of limits for a static Gaussian Sachdev--Ye--Kitaev
Hamiltonian. Taking the number of Majoranas to infinity first, we derive
the normalized conformal two-point function and the residual entropy for
finite mixtures of fixed even interaction orders. The smallest order
determines the infrared exponent and the entropy per Majorana. When
this order is at least four, the thermally regularized squared
anticommutator of distinct sites, multiplied by the system size, has a
deterministic limit. Its leading large-time term is
$A_\beta e^{\lambda_\beta t}$, with $A_\beta>0$,
$0<\beta\lambda_\beta<2\pi$ and $\beta\lambda_\beta\to2\pi$ at low
temperature. We obtain the retarded ladder by marking paths in thermal
moments and controlling all time derivatives on the thermal strip.
Taking the long-time distribution first, we prove a sharp
thermalization criterion for the quartic model. For any pure input and
cut fixed before the disorder, the reduced state on $m$ of $n$ complex
modes approaches the maximally mixed state in trace norm exactly when
$n-2m\to+\infty$. Near half size its rescaled spectrum obeys the
Marchenko--Pastur law and the entropy exhibits the Page correction.
\end{abstract}

\vfill
\begin{center}
\small
\textbf{Order of limits}\par\smallskip
\begin{tabular}{@{}llp{0.41\linewidth}@{}}
\toprule
 & Interaction orders & Successive limits \\
\midrule
\hyperref[th:ir]{Equilibrium} & $q\ge2$ & $N\to\infty$, then $\beta\to\infty$ \\[4pt]
\hyperref[th:chaos]{Growth exponent} & $q\ge4$ & $N\to\infty$, then $t\to\infty$ at fixed
$\beta$, then $\beta\to\infty$ \\[4pt]
\hyperref[th:page]{Thermalization} & Pure quartic & Long-time law at fixed $H$,
then $N\to\infty$ \\
\bottomrule
\end{tabular}

\smallskip
Here $q$ is the smallest interaction order present.
\end{center}
\vfill

\clearpage
\tableofcontents
\clearpage

\section{Introduction}

The same static disordered Hamiltonian can exhibit exponential growth of
a local perturbation and leave a large subsystem almost maximally mixed.
The two statements probe very different parts of the dynamics. In a
finite system a squared anticommutator is bounded for all time. Its
growth exponent becomes visible if one first extracts a term of order
$1/N$. At the other extreme, taking the time average at fixed $N$
resolves every exact energy resonance. The resulting state retains the
amplitudes in the eigenspaces of a single Hamiltonian. How much of this
information can one detect on nearly half the system?

We address both questions for Majorana SYK. The equilibrium calculation
also answers a counting question. If the energy per Majorana may exceed
its minimum by an arbitrarily small fixed amount, how many states remain?
The pressure at low temperature has a linear term determined by the edge.
The constant left after subtracting it gives the exponential rate of this
count. We compute that constant and the full leading two-point profile
on the thermal circle. The profile supplies the test function that
determines the low-temperature growth exponent.

\subsection{The model}

Let $N$ be even. On the irreducible complex Clifford module of dimension
$2^{N/2}$ take Hermitian generators $\{\chi_i,\chi_j\}=\delta_{ij}I$.
We also use unitary generators $\psi_i=\sqrt2\chi_i$. Let
$\mathcal R$ be a nonempty finite set of positive even integers and
$c_r>0$ for $r\in\mathcal R$, all fixed as $N$ grows. For $N\ge\max\mathcal R$
put
\begin{equation}\label{eq:H}
 H=\sum_{r\in\mathcal R}\sum_{|A|=r}g_A W_A,\qquad
 W_A=i^{r/2}\prod_{j\in A}^{\nearrow}\chi_j,\qquad
 g_A=\sigma_A J_A,\quad
 \sigma_A^2=\frac{(r-1)!\,c_r}{N^{r-1}} .
\end{equation}
The $J_A$ are independent standard real Gaussians. Equivalently
$g_AW_A=\kappa_rJ_A\Psi_A$, where
$\Psi_A=2^{r/2}W_A$ and $\kappa_r=2^{-r/2}\sigma_A$.
Write
\[
 q=\min\mathcal R,\qquad d=1/q,\qquad a=2d,\qquad
 V(x)=\sum_{r\in\mathcal R} c_r x^r/r .
\]
The usual pure model has $\mathcal R=\{q\}$ and $c_q=1$.
Use ordinary traces and natural logarithms. With $\beta>0$ let
$Z=\Tr e^{-\beta H}$, $\rho=e^{-\beta H}/Z$ and
$\langle X\rangle=\Tr(\rho X)$. We distinguish the two time conventions
\[
 X(z)=e^{zH}Xe^{-zH},\qquad X[t]=X(it).
\]
All probability statements concern the disorder unless a time law is
specified.

\subsection{Equilibrium and the edge population}

\begin{theorem}[Conformal limit and residual entropy]\label{th:ir}
At fixed $\beta>0$, the empirical correlation
$N^{-1}\sum_i\langle\chi_i(\beta u)\chi_i\rangle$ converges in probability
uniformly on $[0,1]$ to a deterministic function $G_\beta$.
It extends holomorphically to $0<\Re u<1$. Locally uniformly there,
\begin{equation}\label{eq:ir3}
 \lim_{\beta\to\infty}\beta^a G_\beta(u)
 = b\left(\frac{\pi}{\sin\pi u}\right)^a,\qquad
 b^q=\frac{(\tfrac12-d)\tan(\pi d)}{\pi c_q}.
\end{equation}
The branch is positive on $(0,1)$. At $q=2$ take $b=1/(\pi\sqrt{c_2})$.
At fixed physical separation $t>0$ the limit
$g(t)=\lim_{\beta\to\infty}G_\beta(t/\beta)$ exists and
$g(t)\sim b t^{-a}$ as $t\to\infty$.

The pressures $N^{-1}\log Z$ and $N^{-1}\log\E Z$ have the same
differentiable limit $P(\beta)$, almost surely for the first. Almost surely
$E_{\min}(H)/N\to-e$ for a deterministic $e$, and
\begin{equation}\label{eq:ir1}
 P(\beta)=\beta e+s_q+o(1),\qquad
 s_q=\tfrac12\log 2-\int_0^{1/q}\pi(\tfrac12-x)\tan(\pi x)\,dx .
\end{equation}
The Gibbs entropy per Majorana tends to $s_q$ when $N\to\infty$ and
then $\beta\to\infty$. Counting multiplicities, almost surely
\begin{equation}\label{eq:ir2}
 \lim_{\epsilon\downarrow0}\limsup_{N\to\infty}
 \frac1N\log\#\{j:E_j(H)\le E_{\min}(H)+N\epsilon\}=s_q ,
\end{equation}
with the same value for the lower limit.
\end{theorem}

The order $q=2$ gives $s_2=0$. Every higher minimum order gives a
positive rate. For example, at $q=4$ the rate is about $0.2324$ per
Majorana. The width $N\epsilon$ in \eqref{eq:ir2} is extensive at the
inner limit. The theorem also gives the covariance of the limiting Wick
law for fixed thermal words, proved in Section~\ref{sec:ir1.5}.

\subsection{Thermal growth}

For two fixed distinct sites $i,j$ put
\begin{equation}\label{eq:obs}
 K_{ij}(t)=\{\chi_i[t],\chi_j\},\qquad R=\rho^{1/2},\qquad
 C_N(t,u)=N\Tr\big(RK_{ij}(t)R K_{ij}(u)\big).
\end{equation}
On the diagonal this is $N\|\rho^{1/4}K_{ij}(t)\rho^{1/4}\|_2^2$,
with the ordinary Hilbert--Schmidt norm. The two anticommutators are
separated by half a thermal circle.

\begin{theorem}[Thermal exponent and saturation]\label{th:chaos}
Suppose $q\ge4$. At every fixed $\beta>0$, $C_N$ converges in probability
locally uniformly on $[0,\infty)^2$ to a deterministic continuous kernel
$C_\beta$. The means converge locally uniformly as well. There are
$A_\beta,\delta_\beta>0$ and $\lambda_\beta$ such that, as $t\to\infty$,
\begin{equation}\label{eq:ch1}
 \begin{aligned}
 C_\beta(t,t)&=A_\beta e^{\lambda_\beta t}
      +O_\beta\!\left(e^{(\lambda_\beta-\delta_\beta)t}\right),\\
 0&<\beta\lambda_\beta<2\pi,\qquad
 \lim_{\beta\to\infty}\beta\lambda_\beta=2\pi .
 \end{aligned}
\end{equation}
\end{theorem}

At fixed $N$ the bound $C_N(t,t)\le N$ follows from Schatten H\"older. A separate
finite-size estimate in Section~\ref{sec:ch2.4} controls how early
the unscaled observable can become appreciable. The time at which
it reaches a fixed threshold remains open.

\begin{corollary}[A growing time interval]\label{cor:window}
For each fixed $\beta>0$ there are deterministic $h_N\to\infty$ with
$h_N=o(\log N)$ such that
\[
 \sup_{h_N\le t\le 2h_N}
 \left|\frac{\Tr(RK_{ij}(t)R K_{ij}(t))}
 {N^{-1} A_\beta e^{\lambda_\beta t}}-1\right|
 \xrightarrow{\mathbb P}0 .
\]
The same conclusion holds deterministically with the disorder mean
in the numerator.
\end{corollary}
\begin{proof}
For each integer $k\ge1$ take $N_k\ge e^{k^2}$ strictly increasing
so that for $N\ge N_k$ the supremum error between $C_N$ and $C_\beta$
on $[0,2k]^2$ exceeds $1/k$ with probability at most $1/k$, and the
supremum error for the means is at most $1/k$. Take $h_N=k$ on
$[N_k,N_{k+1})$ and apply \eqref{eq:ch1}. The unscaled leading term
is at most $N^{-1+o(1)}$ throughout the interval.
\end{proof}

\subsection{A macroscopic subsystem}

For this result take $\mathcal R=\{4\}$, put $N=2n$, and choose any
initial density matrix $\rho_{\rm in}$ and any real $2m$-plane of
Majorana directions before sampling $H$. Both choices may vary with
$N$. By orthogonal invariance we may use the first $2m$ directions.
They generate a full matrix factor $A$ of size $a_A=2^m$.
Let $B$ be its commutant, of size $b_B=2^{n-m}$, and write
$c=a_A/b_B$. Use ordinary partial traces in this factorization. Set
\[
 \rho(t)=e^{-itH}\rho_{\rm in}e^{itH},\qquad
 \rho_A(t)=\Tr_B\rho(t).
\]
A bar denotes averaging with $t$ uniform on $[0,T]$ followed by
$T\to\infty$ at fixed $N,H$. The corresponding distribution exists
for continuous functions of the state. Indeed, integration of characters
on the closure of the one-parameter group of energy phases gives Haar
measure there by uniform approximation. Convergence for time-dependent
quantities below uses the joint disorder and long-time law.

For $0<c\le1$ write $\pi_c$ for the mean-one Marchenko--Pastur law
\[
 d\pi_c(x)=\frac{\sqrt{(x_+-x)(x-x_-)}}{2\pi c x}
       \id_{[x_-,x_+]}(x)\,dx,\qquad x_\pm=(1\pm\sqrt c)^2,
 \qquad \pi_0=\delta_1 .
\]
Write $S$ for the von Neumann entropy.
\begin{theorem}[Macroscopic thermalization and Page transition]\label{th:page}
For the static quartic model the following statements hold.
\begin{enumerate}
\item If $n-2m\to+\infty$, then
$\E\,\overline{a_A\Tr\rho_A(t)^2-1}\to0$.
The reduced state approaches both $I/a_A$ and the reduction of the
energy-matched Gibbs state in mean trace norm. Its von Neumann and
second R\'enyi entropies equal $\log a_A+o(1)$ in $L^1$.
\item For pure input and $m\le n/2$, the empirical eigenvalue law of
$a_A\rho_A(t)$ approaches $\pi_c$ weakly in probability, in the sense
of differences against every bounded continuous test. In $L^1$,
\begin{align*}
 a_A\Tr\rho_A(t)^2 &= 1+c+o(1),\\
 S(\rho_A(t)) &= \log a_A-c/2+o(1),\\
 \|\rho_A(t)-I/a_A\|_1 &= \int |x-1|\,d\pi_c(x)+o(1).
\end{align*}
For pure input of arbitrary cut size, $n-2m\to+\infty$ is necessary
and sufficient for trace-norm convergence in probability to either
reference state in part~1.
\item For each fixed $\theta<1$, the dephased state
$\bar\rho=\overline{\rho(t)}$ satisfies
$\E(a_A\Tr\bar\rho_A^2-1)\to0$ whenever $m\le\theta n$.
The corresponding assertion holds for $B$ when $n-m\le\theta n$.
\end{enumerate}
\end{theorem}

For instance, at an equal cut the mean entropy loss tends to
$1/2$ nat, whereas the loss for the time-averaged state tends to
zero. Above half, a pure state has reduced rank at most $b_B$ and
hence trace-norm distance at least $2(1-b_B/a_A)$ from $I/a_A$.
The Gibbs temperature in the theorem matches the mean energy of the
chosen input in each sample. Its inverse can have either sign.
The proof uses the long-time distribution first and gives no estimate
on the time to reach it.

\subsection{Relation to earlier work}

\paragraph{Thermodynamics.}
Maldacena and Stanford \cite{MS} computed the conformal propagator,
the entropy integral and the retarded eigenvalue used below. Kitaev
and Suh \cite{KS} studied the low-energy expansion and the soft mode.
Other approaches include the distributional limit of a regulated
conformal ansatz \cite{Gurau}, precise numerical expansions
\cite{CT} and flows between interaction orders \cite{AGS}.
Our question is whether the correlation selected by the random
Hamiltonian actually tends to that ansatz, with the prescribed amplitude.
The kinetic term controls the endpoints of the thermal interval even
when it disappears from the interior equation.

The agreement of annealed and quenched pressures has a quantitative
theory based on Majorana commutation indices \cite{ACKK}.
Gamarnik, Pernice, Schmidhuber and Zlokapa \cite{GPSZ} established a
high-temperature pressure limit. For fixed pure even orders $q\ge4$,
Y.~He \cite{He} identified the pressure at every positive temperature
and the limiting spectral edge. Z.~He \cite{ZH} related the resulting
positive branch to the chord formula. In particular, both the pressure
representation at fixed $\beta$ and the slope $e$ in the pure case
are known. We use the positive spectral representation and the Fourier
uniqueness argument of \cite{He}. The proof below derives the limiting
hierarchy directly for the unperturbed ensemble, including mixtures.
In the quartic case Schmidhuber and Zlokapa \cite{SZ} prove
quantitative concentration of the two-point field by the quantum
cavity method. Their orthogonal reconstruction gives a fixed-label
annealed Euclidean Wick formula with error $O_{\beta,k}(N^{-1})$
for words of length $2k$. We use a qualitative sample limit for
all the mixtures in \eqref{eq:H}, valid also for ordered complex
times up to the real-time boundary. In Part II this permits the use
of fixed-word limits after the factor $1/N$ has been extracted.

\paragraph{Real time.}
The scale $2\pi/\beta$ is the chaos bound of Maldacena, Shenker and
Stanford \cite{MSS}. For a review of operator growth bounds see \cite{CLY}. We use the retarded kernel of \cite{MS} with an
explicit choice of regularization. For a calculation based on the
low-energy reparametrization modes see \cite{BAK}. Gu and Kitaev
\cite{GK} related the exponent and prefactor to the largest eigenvalue
of the retarded kernel and its derivative under a single-mode ansatz.
Zhang, Gu and Kitaev \cite{ZGK} give the corresponding frequency-space
equation. Chapman et al.\ \cite{CDGSS} studied the exponent numerically
for deformed models, including the mixture of orders six and four.
We prove that the response in \eqref{eq:obs} selects a single mode by
excluding all other poles on the leading vertical line.

Chen and Lucas
\cite{CL} used irreducible paths on the factor graph to bound operator
growth. Lucas \cite{Lucas} bounded the infinite-temperature size
distribution for Rademacher couplings. Here we evaluate the contribution
of a marked path, retaining the full thermal correlations on it. Diagrammatic dominance in the
large-$N$ expansion and fixed-realization expansions have been studied
in \cite{BNT,Swingle}. Ma, Li and Deng \cite{MLD} proved a
finite-size lower bound on the scrambling time, including the quartic
model at every fixed positive temperature. Their double average and Poisson estimate on
the analytic strip give the critical weighted bound for undifferentiated
Majoranas in the quartic model. We extend the estimate to mixtures and
to derivative probes of arbitrary order with factorial control. This lets us sum the microscopic expansion at order $1/N$ and
prove a single leading exponential at each positive temperature.
Strictness at finite $\beta$ and saturation as $\beta\to\infty$ follow
from two separate estimates on the exact transfer operator.

\paragraph{Long-time states.}
Harrow and Huang \cite{HH,HH2} analyzed trace-distance and entropy
thermalization for a number-conserving free system with a weak
interaction. Pilatowsky-Cameo and Choi \cite{PC} proved local
thermalization under hypotheses on translation invariance, high
temperature, the initial ensemble and energy gaps. For SYK, Zhang
\cite{Zhang} studied the purity after a quench from a special family of
pure states by the large-$N$ saddle. Pathak and Tezuka \cite{PT}
studied entanglement production numerically. Sohal et al.\ \cite{SNSF}
found agreement with Wishart statistics in the late-time spectral form
factor of the reduced density matrix for a single SYK system after a
quench at zero inverse temperature. The small subsystem in the
projected ensembles of Liu and Zhang \cite{LZ} is held fixed under
growth of the measured system. Our cut can stay within a bounded
number of modes of half the system. The limiting law agrees with the
random-state benchmark \cite{Page,ZS,Nechita}, including the order-one
entropy loss, for arbitrary deterministic pure inputs.

Energy conservation makes the choice of input important. Huang,
Tan and Yao \cite{HTY} prove an entropy deficit for eigenstates on
average over macroscopic cuts. Such inputs depend on the disorder.
The dynamical SYK bound in \cite{Huang} assumes that order $N^4$
quartic expectations have order-one magnitude. The square sum for
every state is $O(N^2)$ by \eqref{eq:ma10} below, so this hypothesis
does not occur here. Benigni and Cipolloni \cite{BC} established a
local law and delocalization estimates. Y.~He \cite{HeV} proved
delocalization in deterministic directions and a multiplicity bound
of two. We need control of the entire reduced density matrix as well
as bounded-order relations between distinct energies. The tree growth
of a single Majorana in \cite{RSS} motivates our decomposition on a
whole space of Majorana monomials of a given degree.

\subsection{How the proofs fit together}

\textit{Part I.} We turn equal-time moments into commuting bounded
two-time operators. Every character then solves the same scalar
Schwinger--Dyson equation. A rescaling on the line gives a nonlinear
equation with no distinguished length. To prove rigidity we weight
the difference of two solutions by one power of time. An odd
half-line inequality supplies the sign after Fourier transformation.
We then add the difference of the circle and line conformal solutions
to the exact line solution. A pair of pressure bounds controls the
error of this trial function down to $o(1)$ in the pressure.

\textit{Part II.} In the Taylor series of \eqref{eq:obs} the two
copies of the anticommutator must follow the same path at leading
order. Marking the path leaves fixed thermal words to which Part I
applies. A second-moment calculation reduces to a graph with a single
cycle. The derivative bounds on the strip propagate these coefficients
to every fixed real time. The spectral equation then yields a compact
positive operator. Its leading eigenvalue crosses one transversally.
We locate the crossing at low temperature using compact frequency
tests and the conformal limit of Part I.

\textit{Part III.} This proof starts afresh from \eqref{eq:H}.
Algebraic nonresonance gives the moments of the long-time phases.
To control their matrix coefficients we study the projection onto
operators commuting with $H$. A decomposition into trees separates a
bounded number of exceptional directions in each fixed degree. A
fermionic coefficient estimate promotes this information to a sum
over exponentially many observables on a specified cut. The two
marginals of the dephased state then determine the limiting singular
values of a matrix sum with random phases.

\paragraph{Why two orders of limits are needed.}
To see what information is lost by taking only one limit, consider
a pure initial state and $m=n/2$. By Theorem~\ref{th:page}, its
normalized purity $a_A\Tr(\rho_A(t)^2)$ approaches two in the
long-time law. The dephased marginal has normalized purity tending
to one. The difference is exactly
\[
 a_A\,\overline{\Tr\big((\rho_A(t)-\bar\rho_A)^2\big)}.
\]
It comes from pairing opposite nonzero energy gaps. In contrast,
Theorem~\ref{th:chaos} concerns a response whose unscaled large-$N$
limit vanishes at every fixed time. Its proof must retain a small
quantity through the passage to that limit. The phase calculation
and the response calculation therefore require different ways of
keeping terms that disappear under averaging.

\part{Equilibrium and the infrared limit}

\section{The thermal limit at fixed temperature}\label{sec:ir1}

We prove Theorem~\ref{th:ir} and the fixed-word limit needed for
Theorem~\ref{th:chaos}. The first step is to remove a possible source of
randomness from the Schwinger--Dyson equation. We initially keep the
limiting two-point field as a commuting family of operators. Positivity of
its sine coefficients will force this family to be scalar.

\subsection{Equal-time algebra}\label{sec:ir1.1}

For now use the positive annealed state
$\Phi_N(X)=\E\Tr(e^{-\beta H}X)/\E Z$, and put $D=[H,\cdot]$. Consider the fields $D^j\psi_i$
at time zero, their products, and normalized label averages, in particular
\[
 X_{rs}=N^{-1}\sum_i (D^r\psi_i)(D^s\psi_i),\qquad B_n=X_{n0}.
\]

Here $r,s,n$ indexing derivatives may be any nonnegative integers. We will use the following
elementary bounds.

\begin{itemize}
\item For a fixed number $l$ of fields and total derivative order $m$, absolute values of their
annealed moments are bounded by $C_l C^m m!$ uniformly in the labels and $N$, with constants
allowed to depend on the model and on a compact range of $\beta$. The same estimate holds with
the fields separated in the trace by exponentials $e^{-t_j H}$ with $\Re t_j\ge0,\ \sum
t_j=\beta$ and $\sum|t_j|$ bounded (constants may depend on this bound), still divided by $\E
Z$. In particular it holds in the closed Euclidean time-ordering simplex. Averaging labels
preserves it.
\item With a fixed total number of fields and derivatives, distinct root labels may be treated as
graded commuting across their derivative strings, up to $O(1/N)$ \emph{in moments}. In
particular the $X_{rs}$ and their polynomial expressions commute in limiting moments, also
past any fixed single-site strings in such moments. Here exchanges are made at equal time.
Repeated labels in distinct normalized averages can be discarded with the same error.

\end{itemize}

Indeed expand the nested commutators from each root outwards. An inserted even monomial must
meet the current support. Each step costs at most a factor two apart from its coefficient.
Apply Gaussian integration by parts to the $m$ Gaussian factors. This yields the usual partial
pairings, with the unpaired variables differentiating the trace exponentials. A pair
identifies the two sets and supplies a factor $\kappa_r^2$. An unpaired insertion also
supplies $\kappa_r^2$ after the trace differentiation. For real nonnegative time intervals the
differentiated exponential integrals cost at most $\beta$ per derivative because after summing the
orders of insertion the simplex factorial cancels. For complex intervals one can instead use
$\sum |t_j|$ on bounded subsets. Schatten Hölder bounds each inserted trace by $Z$, since all
bare monomials are unitaries. Each new set (singleton or first member of a pair) has at most
$C(1+m)N^{r-1}$ choices, canceling the scale of $\kappa_r^2$. A second member is already
fixed. There are at most $2^m m^k$ partial pairings with $k$ pairs. The resulting bound is
$C_l C^m(1+m)^m$, as required after changing $C$. If all roots of two groups are distinct and
the supports first connect, a new set must meet two previously separate groups and loses one
free label. A forced second occurrence cannot make the first connection since it must already
meet the support where it is used. This proves the second assertion (one can track unions of
all labels ever visited, larger than the current supports). The estimate is for exchanging
equal-time factors inside the original expansion, where disjoint homogeneous monomials have
the graded sign, before performing integration by parts on the remaining terms.

Pass to any subsequence on which the countable polynomial moments converge and denote the
limiting functional by $\ell$. On the commutative polynomial algebra of the $X_{rs}$ it is a
positive state. In its moment quotient,
\begin{equation}\label{eq:ir4}
 DX_{rs}=X_{r+1,s}+X_{r,s+1}=0.
\end{equation}

To see this let $Y=X_{rs}$. The nonnegative double commutator $\Phi_N([Y^*,[H,Y]])$ tends to
zero by the preceding commutation estimate. In an eigenbasis it weights $|Y_{kj}|^2$ by
$(e^{-\beta E_j}-e^{-\beta E_k})(E_k-E_j)$, with the same expectation and normalization. For
$|E_k-E_j|\le L$ this controls $\Phi_N((DY)^*DY)$ there by a constant depending on $\beta,L$.
On the complement use $L^{-2}\Phi_N((D^2Y)^*D^2Y)$, uniformly small for large $L$. Thus $DY$
vanishes in limiting squared norm. Cauchy--Schwarz and commutation give \eqref{eq:ir4} against
arbitrary polynomial probes. Consequently
\begin{equation}\label{eq:ir5}
 X_{rs}=(-1)^s B_{r+s},\qquad B_n^*=B_n,\qquad B_0=1 .
\end{equation}

\subsection{From germs to bounded Euclidean bilocals}\label{sec:ir1.2}

Complete the polynomials modulo null vectors for the inner product given by $\ell$, with
cyclic vector $\mathbf{1}$. For every polynomial $Q$, the numbers
\[
 m_n=\ell(Q^*Q B_n)
\]
are moments of a finite positive measure $\mu_Q$ on the real line. Indeed their Hankel
matrices are positive since the limiting averaged Gram matrices for $(D^r\psi_i)Q$ have
entries $(-1)^{r+s}m_{r+s}$ by \eqref{eq:ir5}. Apply the Hamburger moment theorem. The
factorial bound gives an exponential moment around zero and uniqueness.

Consider
\[
 F_{Q,N}(t)=N^{-1}\sum_i\Phi_N\big(\psi_i(t)\psi_i Q^*Q\big),\qquad 0\le t\le\beta ,
\]
where the probe means the corresponding finite polynomial. These functions and all their
derivatives are uniformly bounded by the factorial estimates of Section~\ref{sec:ir1.1} (a
fixed additional number of differentiations in $Q$ only changes constants and polynomial
factors in the order). They converge along the chosen subsequence to a real analytic function
on the closed segment, with the prescribed Taylor coefficients $m_n/n!$ at zero. Indeed
compactness and the convergent Taylor series identify all subsequential limits. Cyclicity
gives at $\beta-t$ the expression with word $\psi_i Q^*Q\psi_i(-t)$. Its Taylor coefficients
at $t=0$ equal the same limiting coefficients by \eqref{eq:ir5} and equal-time commutation
past the probe. Thus the limit is symmetric.

This limit is $\int e^{tx}\,d\mu_Q(x)$ throughout the segment. For clarity, the negative half
of the integral is analytic for positive real $t$. If the positive half had a finite abscissa
of convergence in $(0,\beta]$, analytic continuation through that point would bound its
moments there by $C^{n+1}n!$, by taking the derivatives from below and monotone convergence.
This would extend convergence past the abscissa. Thus there is no such point. Symmetry and log
convexity now give
\[
 0\le \int e^{tx}\,d\mu_Q(x)\le\ell(Q^*Q) .
\]

Polarization defines positive contractions $B(t)$ with these quadratic forms,
$B(0)=B(\beta)=I$, $B(\beta-t)=B(t)$. They are weakly holomorphic and locally bounded on
$0<\Re t<\beta$ by the same integral bound and polarization, hence operator holomorphic there. At both endpoints they are strongly continuous by positivity and contractivity. For small
positive $t$ and polynomial $Q$,
\[
 B(t)Q=\sum_{n\ge0}\frac{t^n}{n!}B_n Q.
\]

The vector series converges by bounding squared norms with the factorial estimates and using
$\sqrt{(2n)!}\le 2^n n!$. Pairing with polynomials gives equality by analytic continuation
from the Taylor germs. In exactly the same way the joint series for any fixed number of
factors converges absolutely in vector norm when the sum of the times is sufficiently small
(use total order in this estimate). Iterated expansion, first on individual polynomial terms,
identifies it with the corresponding product of contractions. The factors therefore commute
for small times and, by analytic continuation, for all times.

Here is the consequence we shall need. In an annealed \emph{time-ordered} word of bilocals at
distinct sites with endpoints $0\le s_j\le t_j\le\beta$, originally paired in the order
$\prod_j[\psi_{i_j}(t_j)\psi_{i_j}(s_j)]$, the limit, including the fermionic time-ordering
sign, is
\begin{equation}\label{eq:ir6}
 \big(\mathbf{1},\ \prod_j B(t_j-s_j)\mathbf{1}\big).
\end{equation}

Indeed permutations of labels preserve the annealed state (the orientation signs can be
absorbed into the independent Gaussians). Thus a distinct tuple may be averaged over labels.
In an ordered chamber, derivatives at the all-zero corner are computed at equal time. Graded
commutation restores the pairing, canceling the time-ordering sign. Equation \eqref{eq:ir5}
then gives exactly the product series in the differences. The derivative estimates in
Section~\ref{sec:ir1.1} hold throughout each closed chamber, so convergence of the functions
follows first near zero and then throughout by real analyticity and compactness. Take
continuous limits within the chamber at its faces. At coincident times use the specified
pairing order within a site. The same proof works for any number of pairs fixed independently
of $N$. In \eqref{eq:ir6} there is \emph{one pair per site}.

\subsection{Closing the hierarchy}\label{sec:ir1.3}

On the cyclic subspace generated by the bounded $B(t)$ let $F(t)=B(t)/2$. Extend symmetrically
on the segment as already specified and antiperiodically outside it. For $0<t<\beta$ we claim
\begin{equation}\label{eq:ir7}
 F'(t)=\int_0^\beta V'(F(t-s)) F(s)\,ds .
\end{equation}

To check this, test between products of $B(t_j)$ applied to $\mathbf{1}$, using \eqref{eq:ir6}
with additional distinct spectator pairs, one endpoint of each at zero. Differentiate the
distinguished factor $\psi_i(t)\psi_i/2$ in the ordered chamber. The commutator contributes
$\sum_{A\ni i}\kappa_r J_A(\Psi_A\psi_i)(t)\psi_i$.
Gaussian integration by parts inserts $-\kappa_r\int_0^\beta\Psi_A(s)\,ds$ into the
time-ordered trace, because all time factors are exponentials of $-H$ between bare operators.
Terms with an extra spectator label in $A$ cost $O(N^{-1})$ by Hölder and counting. In the
others there is exactly one pair at each label. For $s>t$ their sign in
$\mathcal T[\Psi_A(s)(\Psi_A\psi_i)(t)\psi_i]$
is positive, as is seen by collapsing the ordered bare word to $\Psi_A^2\psi_i^2=1$. For $s<t$
it is negative since the odd $(\Psi_A\psi_i)$ anticommutes with $\Psi_A$. Distinct spectator
pairs do not change that sign. With $2^r\kappa_r^2\binom{N-1}{r-1}\to c_r$, \eqref{eq:ir6}
gives \eqref{eq:ir7}, using the odd antiperiodic extension for negative arguments. One can
integrate in $t$ first since distinct-site crossings contribute no jump and the estimates give
dominated convergence. The right side is continuous in the open interval, so the identity
holds there, including at spectator times.

Take the unital commutative $C^*$-algebra generated by the contractions on this cyclic
subspace. Integrals in \eqref{eq:ir7} are norm limits away from endpoints and the omitted
intervals cost at most their length times a constant. A character gives a scalar symmetric
solution $f(t)$, $0\le f\le1/2$. To verify its boundary condition in norm, note that the right
side has bounded norm, hence $F$ has norm limits at the ends, necessarily $I/2$ by strong
continuity. With $v_k=(2k+1)\pi/\beta$, put $A_k(h)=\int_0^\beta h(t)\sin(v_kt)\,dt$. The
coefficients $A_k(f)$ for $k\ge0$ are nonnegative because the operator integral is positive on
polynomial probes by the measure representation and
\[
 \int_0^\beta e^{xt}\sin(v_k t)\,dt=\frac{v_k(1+e^{\beta x})}{v_k^2+x^2}.
\]

Integrating \eqref{eq:ir7} against $e^{iv_kt}$, with the endpoint contribution $-1$, yields
\begin{equation}\label{eq:ir8}
 A_k(f)\big(v_k+A_k(V'(f))\big)=1 .
\end{equation}

In particular $A_k(f)>0$. For two solutions subtract \eqref{eq:ir8} in reciprocal form,
multiply by the difference of $A_k(f)$ and sum. By Parseval on symmetric functions (the odd
sine frequencies are complete there),
\[
 \int_0^\beta(f_1-f_2)(V'(f_1)-V'(f_2))\,dt
 =-\frac{2}{\beta}\sum_{k\ge0}
 \frac{(A_k(f_1)-A_k(f_2))^2}{A_k(f_1) A_k(f_2)}\le0 .
\]

Since $V'$ is strictly increasing the two solutions agree. Since characters separate points, $F(t)$ is scalar on the cyclic subspace,
independently of subsequence, and \eqref{eq:ir6} factorizes. Write this scalar as
$G_\beta(t/\beta)$. Symmetry of the transform of $\mu_{\mathbf{1}}$ gives the normalized Lehmann representation
\begin{equation}\label{eq:ir9}
 G_\beta(t/\beta)=\int_{[0,\infty)}
 \frac{e^{-tE}+e^{-(\beta-t)E}}{2(1+e^{-\beta E})}\,d\rho_\beta(E)
\end{equation}
with $\rho_\beta$ a probability. Indeed the representing measure and its reflection with
exponential tilt agree by uniqueness of the Laplace transform. The solution varies
continuously in $\beta$ after rescaling to the unit interval by \eqref{eq:ir7}, compactness,
and uniqueness (nonnegative sine coefficients pass to limits, and \eqref{eq:ir8} excludes
zero).

\subsection{A bound for fermionic coefficients}\label{sec:coeff}
We will use the following estimate both to remove the partition weight
and to sum over a macroscopic subsystem in Part III. At fixed degree its
order agrees with the commutation-index bound of \cite{ACKK}.

\begin{lemma}[Fermionic weights]\label{lem:weights}
For a set $T$ write $\psi_T$ for the increasing product of its unitary
generators. For $0\le j\le L$ put
\[
 U(j,L)=\exp\!\big(\tfrac L2 h(j/L)\big),\qquad
 h(x)=-x\log x-(1-x)\log(1-x),
\]
with endpoint values by continuity and $U(0,0)=1$. Write $U_j=U(j,N)$.
For a matrix $Y$ of trace norm at most one set $w_T=|\Tr(Y\psi_T^*)|^2$.
If $A\subseteq[N]$ has size $M$, then
\begin{equation}\label{eq:ma10}
 \sum_{|T|=j}w_T\le U_j,\qquad
 \sum_{\substack{|T\cap A|=u\\ |T\setminus A|=v}} w_T
 \le U(u,M)U(v,N-M).
\end{equation}
Both bounds also hold with $w_{T^c}$ in place of $w_T$.
\end{lemma}

\begin{proof}
By singular value decomposition and convexity it suffices to consider
$Y=|v\rangle\langle u|$ for unit vectors $u,v$. Take the matrix
element of $\prod_j(1+i t_j\psi_j\otimes\psi_j)$ between $u\otimes v$
and $v\otimes u$. The term for $T$ is
\[
 i^{|T|}(-1)^{|T|(|T|-1)/2} w_T\prod_{j\in T}t_j .
\]
The phase is one on even grades and $i$ on odd grades. For nonnegative
parameters either partial sum is bounded by the operator norm
$\prod_j(1+t_j^2)^{1/2}$, since each factor is a scalar times a unitary.
Choose one common parameter or two, one in each region, and use
$\inf_{t>0}(1+t^2)^{L/2}/t^j=U(j,L)$. Multiplying $Y$ by full parity
interchanges $T$ and $T^c$ up to phases.
\end{proof}

\subsection{Sample correlations and pressure}\label{sec:ir1.4}

For fixed disorder, $N^{-1}\sum_i\langle\psi_i(t)\psi_i\rangle$ has a
positive spectral probability on signed energy differences, with moments $\langle B_n\rangle$,
and the same reflection with exponential tilt. Under disorder tilted by $Z/\E Z$, these
moments converge in squared mean to those of $\mu_{\mathbf{1}}$. In fact the variance bound by
Cauchy--Schwarz in the sample state uses
$\Phi_N((B_n-m_n)^*(B_n-m_n))\to0$ for $m_n=\ell(B_n)$. To see this, differentiate the
joint vector series at zero, since all $B(t)$ act as scalars on $\mathbf{1}$. As this holds
along every converging moment subsequence, the assertion holds for the full sequence. Moment
determinacy and the subsequence criterion give weak convergence in probability. Passing to
absolute differences gives \eqref{eq:ir9} with convergence uniform on the segment by truncating to
a compact energy interval using tightness and then applying uniform continuity and the bound $1/2$.

To remove the tilt, apply Lemma~\ref{lem:weights} to $Y=\rho$.
For fixed $r$, $U_r\le(eN/r)^{r/2}$, so the Euclidean gradient in
the standard Gaussian coordinates satisfies
\begin{equation}\label{eq:gradient}
 \|\nabla_J\log Z\|^2=\beta^2\sum_r\kappa_r^2
 \sum_{|A|=r}\langle\Psi_A\rangle^2
 \le C\beta^2 N^{1-q/2}.
\end{equation}
Gaussian concentration bounds both centered exponential moments at parameters $\pm1$, and so
$\E_{\rm tilted}[(\E Z/Z)^2]=\E Z\,\E(1/Z)$ is uniformly bounded. This proves the claimed
sample convergence, and also shows that the almost sure and annealed pressures coincide in the
limit, by Borel--Cantelli and Jensen's inequality with the exponential moment bound.

For pressure, differentiate $N^{-1}\log\E Z$ and integrate the disorder once by parts. The
resulting term for order $r$ is
$\kappa_r^2\binom Nr N^{-1}\int_0^\beta\Phi_N(\Psi_A(t)\Psi_A)\,dt$ for any one $r$-set $A$.
By \eqref{eq:ir6} this yields
\begin{equation}\label{eq:ir10}
 P(0)=\tfrac12\log2,\qquad
 P'(\beta)=\beta\int_0^1 V(G_\beta(u))\,du .
\end{equation}

Indeed the derivatives are bounded on every compact interval so one may integrate first, and
the limiting integrand is continuous. Almost sure pressure convergence holds simultaneously at
all positive temperatures by convexity from a countable dense set, and its derivatives
converge by differentiability. Also $E_{\min}/N\to-e$ almost surely where
$e=\lim_{\beta\to\infty}P(\beta)/\beta$. Indeed
\[
 -E_{\min}/N\le (N\beta)^{-1}\log Z\le -E_{\min}/N+\log 2/(2\beta).
\]
At one fixed $\beta$ this bounds the sequence of ground energy densities.
Any two subsequential limits are within $\log 2/(2\beta)$ of each other
for every $\beta>0$, proving both limits.

\subsection{A Wick law at fixed sites and complex times}\label{sec:ir1.5}

Compare the annealed Euclidean reconstruction in \cite[Section 6 and
the appendix on coincident times]{SZ}. In the next proposition the
expectation on the left is taken at the given disorder sample.

\begin{proposition}[Fixed thermal words]\label{prop:wick}
For any fixed finite word of the normalized fields
$\chi_j=\psi_j/\sqrt2$, with fixed site labels and complex times $\beta\ge\Re
z_1\ge\cdots\ge\Re z_l\ge0$, one has in probability
\begin{equation}\label{eq:ir10a}
 \left\langle\chi_{i_1}(z_1)\cdots\chi_{i_l}(z_l)\right\rangle
 \ \longrightarrow\
 \sum_{\pi}\operatorname{sgn}(\pi)
 \prod_{(j,k)\in\pi,\ j<k}
 \mathbf{1}_{i_j=i_k}\,G_\beta((z_j-z_k)/\beta).
\end{equation}

The sum is over pairings, with the sign of bringing the pairs together in their internal
order. It is zero for odd length. At the boundaries of the strip use
\eqref{eq:ir9} with the indicated word order. In particular the formula
applies to fixed real times in arbitrary order.
\end{proposition}

\begin{proof}
First average a word in which a prescribed pairing has distinct root labels, one label per
pair, over injections of those labels into $[N]$, \emph{at fixed sample}. Replace all times by
$\tau z_j$, $0\le\tau\le1$. Every derivative of this averaged expectation at $\tau=0$
converges in probability to that of the corresponding signed product of the $G_\beta$ in
\eqref{eq:ir10a}, without the label indicators. Indeed the derivative there is a sample
expectation of a polynomial sum of averaged derivative words. In limiting moments the paired
groups can be collected with the prescribed sign by Section~\ref{sec:ir1.1}, and the injection
restriction dropped with vanishing error. This applies to the word and its squared norm
(between different copies of an injection in that norm, collisions have fraction $O(1/N)$).
The resulting polynomials in the $B_n$ act by scalars on $\mathbf{1}$, as in
Section~\ref{sec:ir1.4}. Equation \eqref{eq:ir5} gives the difference of the times in each pair. Sample
Cauchy--Schwarz and removal of the tilt prove convergence of the derivatives.

To propagate from the germ, tilt instead by $Z^2/\E Z^2$. All these fixed powers give mutually
contiguous laws by the bound on the log gradient. Under this tilt the $L^2$ norm of the $m$th
derivative of the sample expectation along the segment is bounded by $C K^m m!$, uniformly on
$[0,1]$, with constants depending on the fixed word and times. To see this, square the
differentiated trace in modulus. Denominators cancel and there are two traces, with total
derivative order $2m$. Apply the counting of Section~\ref{sec:ir1.1} to their product,
allowing partial pairings also between the two traces. The differentiated exponentials cost at
most the sum of the absolute lengths on both contours per insertion, and Hölder bounds the
bare product by $Z^2$. The multinomial factors from differentiating along the segment cost at
most $(\sum |z_j|)^{2m}$. Take the square root. The same estimate holds for each injection and
hence for their average. Taylor's formula with integral remainder now propagates convergence
in probability of each fixed derivative from a point to points at distance less than $1/(2K)$,
since for derivative order $j$ the remainder after $m-1$ terms has norm at most $C
K^{m+j}(m+j)!|\Delta\tau|^m/m!$. First take the large-$N$ limit for the finite sum, then let
$m$ grow. The limiting product has analytic continuation along the whole segment by the
exponential moments past both ends established in Section~\ref{sec:ir1.2}. Finitely many such
steps suffice.

Finally the disorder law is orthogonally invariant because an orthogonal change of the generators
acts by an orthogonal exterior power on each independent Gaussian coefficient array and is
implemented by a unitary on the full matrix algebra. Thus the distribution for a fixed list of
distinct labels (with repetitions in the word) is unchanged if we replace their direction
vectors by a random orthonormal frame independent of $H$. For fixed frame size we can instead
use independent vectors $v_i$ with entries $N(0,1/N)$, at an $o_{\mathbb P}(1)$ cost. To couple the two frames, multiply by the inverse square root of their Gram matrix, which converges to identity.
The sample trace is multilinear in these directions and bounded by
$2^{-l/2}\prod_j\|v_{i_j}\|$ by Schatten Hölder and the Clifford relations. Conditionally on
$H$, its variance under the independent Gaussian vectors is $O_l(1/N)$ by the Gaussian
Poincaré inequality, since each directional gradient norm is bounded by a sum of products of the
other vector lengths, with bounded second moments. Its conditional mean by Gaussian pairing is
a sum over label-compatible pairings, assigning an independent uniform site index to each
pair. Index collisions have probability $O_l(1/N)$. The injection result gives
\eqref{eq:ir10a}, and invariance transfers it to the original fixed labels.\end{proof}

Combining this proposition with \eqref{eq:ir3} gives the conformal Wick law for the full hierarchy of fixed
Euclidean words at strictly separated thermal fractions (multiply a word of length $l$ by
$\beta^{al/2}$ after taking its large-$N$ limit). Part II treats the first nonzero correction for the observable in \eqref{eq:obs}.

\section{Infrared rigidity on the line}\label{sec:ir2}

For a positive measure $\rho$ on $[0,\infty)$ set
$m_\rho(v)=\int v/(v^2+E^2)\,d\rho(E)$, $v>0$. For functions on the positive half-line we use
the sine transform
$\mathcal S g(v)=2\int_0^\infty g(t)\sin(vt)\,dt$, with inverse
$\pi^{-1}\int_0^\infty(\cdot)\sin(vt)\,dv$. Improper integrals can equivalently be taken
distributionally on odd extensions.

\subsection{The line equation}\label{sec:ir2.1}

In \eqref{eq:ir9}, the physical sine coefficients are $m_{\rho_\beta}(v_k)$. Products in $V'$
also have positive Lehmann representations. Precisely, conditionally on $E\sim\rho_\beta$,
give it positive sign with probability $1/(1+e^{-\beta E})$ and negative sign otherwise. For
each $r$, take the absolute value of the sum of $r-1$ independent such signed variables and
weight its law by $c_r2^{2-r}$. The sum of these measures is $\nu_\beta$ for $V'(G_\beta)$, as
follows by multiplying the Laplace transforms and using detailed balance. Thus \eqref{eq:ir8}
reads
\[
 m_{\rho_\beta}(v_k)\big(v_k+m_{\nu_\beta}(v_k)\big)=1 .
\]

Since $v m_{\nu_\beta}(v)\to\nu_\beta([0,\infty))$ as $v\to\infty$,
monotone convergence gives
\[
 \int E^2\,d\rho_\beta(E)
 =\lim_{k\to\infty}v_k^2(1-v_k m_{\rho_\beta}(v_k))
 =\sum_r c_r2^{2-r}.
\]
In particular the family is tight. Take a weak limit $\rho$ as $\beta\to\infty$. The negative
signs change each summand in mean absolute value by at most $2/(e_{\rm Euler}\beta)$. Hence
$\nu_\beta$ converges along this subsequence to
$\nu=\sum c_r2^{2-r}\rho^{*(r-1)}$. Taking frequencies tending to any given $v>0$ gives
\begin{equation}\label{eq:ir11}
 \begin{gathered}
 g(t)=\tfrac12\int e^{-tE}\,d\rho(E),\qquad
 V'(g(t))=\tfrac12\int e^{-tE}\,d\nu(E),\\
 M=m_\rho,\ H_0=m_\nu,\qquad M(v)(v+H_0(v))=1.
 \end{gathered}
\end{equation}

Here $M=\mathcal S g$, $H_0=\mathcal S V'(g)$. The transform formulas follow by exponential
regularization. We also have $G_\beta(t/\beta)\to g(t)$ along the subsequence by
\eqref{eq:ir9}, since the difference from the first exponential kernel alone is uniformly
small for fixed $t$ (its numerator after subtraction is $2e^{-\beta E}\sinh(tE)$).

Let $F_\rho(x)=\rho([0,x])$. Positivity gives
$M(v)\ge F_\rho(v)/(2v)$ and
$H_0(v)\ge C F_\rho(v)^{q-1}/v$
by keeping all energies at most $v$. Thus $F_\rho(v)\le C v^a$, and $\nu([0,v])\le C v^{2-a}$
for $v\le1$. Dyadic summation in the Stieltjes integrals and \eqref{eq:ir11} give
\begin{equation}\label{eq:ir12}
 M(v)\asymp v^{a-1},\qquad H_0(v)\asymp v^{1-a}
 \quad(0<v\le1).
\end{equation}

For the second lower bound use $1/M-v$ first for small $v$, then continuity. For $v\ge1$,
$M(v)\asymp 1/v$, $H_0(v)=O(1/v)$. Differentiating gives the same upper estimates with factor
$C_j v^{-j}$ for each derivative of order $j$. In particular $|vM'(v)|\le M(v)$. Likewise
$|g^{(j)}(t)|\le C_j t^{-a-j}$, $0<g(t)\le1/2$, with the corresponding estimates of exponent
$2-a$ for $V'(g)$.

There is only one such line solution obtained from \eqref{eq:ir11}. Indeed for two solutions,
\[
 \int_0^\infty(g_1-g_2)(V'(g_1)-V'(g_2))\,dt
 =\frac1{2\pi}\int_0^\infty (M_1-M_2)(H_{0,1}-H_{0,2})\,dv\le0 .
\]

All four cross integrals are finite by the bounds just proved. The identity follows directly
by Tonelli for positive pairs and
$\int_0^\infty v^2/[(v^2+x^2)(v^2+y^2)]\,dv=\pi/(2(x+y))$.
The sign follows from \eqref{eq:ir11}. Hence $g_1=g_2$. This proves full convergence in the
zero-temperature limit.

\subsection{Equations for a scaling limit}\label{sec:ir2.2}

For $T\to\infty$ rescale
\[
 g_T(t)=T^a g(Tt),\quad h_T(t)=T^{2-a} V'(g(Tt)),\quad
 M_T(x)=T^{a-1}M(x/T),\quad H_T(x)=T^{1-a}H_0(x/T).
\]

By the bounds above these have subsequential smooth local limits $g_*,h_*,M_*,H_*$ on the open
half-line, satisfying
\begin{equation}\label{eq:ir13}
 h_*=c_q g_*^{q-1},\quad M_*H_*=1,\quad
 M_*=\mathcal S g_*,\quad H_*=\mathcal S h_*,\quad
 M_*(x)\asymp x^{a-1},\quad |x M_*'(x)|\le M_*(x).
\end{equation}

All four have differentiated power bounds of every order (respectively exponents
$-a,a-2,a-1,1-a$ as powers of the variable). For the transform statements, test against odd
Schwartz functions. Their vanishing at zero makes the time singularities integrable, including
for $h_*$, and the polynomial bounds handle infinity. Thus no term supported at zero is lost.

The functions $g_c(t)=b t^{-a}$, $h_c(t)=c_q g_c(t)^{q-1}$ solve \eqref{eq:ir13}. In fact for
$0<p<2$ write
\[
 C_p=2\Gamma(1-p)\cos(\pi p/2),\qquad C_1=\pi .
\]

The sine transform of $t^{-p}$ is $C_p x^{p-1}$ by the gamma integral and continuation (or
integration by parts). The reflection formula gives $c_q b^q C_a C_{2-a}=1$. Set $M_c=b C_a
x^{a-1}$, $H_c=1/M_c$. For $q=2$ already $H_*=c_2 M_*$ forces equality. Suppose henceforth in
the rigidity argument that $0<a<1$.

\subsection{A weighted Fourier inequality}\label{sec:ir2.3}

Put
\[
 D_g=g_*-g_c,\quad D_h=h_*-h_c,\quad U=M_*-M_c,\quad W=H_*-H_c .
\]
We have $D_g D_h\ge0$ and
\begin{equation}\label{eq:ir14}
 W=-mU,\qquad m=(M_* M_c)^{-1}>0,\quad
 |x(\log m)'|\le2,\quad m(x)\asymp x^{2-2a}.
\end{equation}

The power estimates now allow a $t^{-2}$ singularity in the product at zero.
To reduce this to a logarithmic divergence we introduce the positive weight $t$
and its frequency representative $\Lambda=|D_x|$ on odd functions (the one-dimensional
multiplier with symbol $|\xi|$).

\begin{lemma}[Weighted half-line inequality]\label{lem:sign} For real smooth $\varphi$
compactly supported in $(0,\infty)$, extended oddly, and positive smooth $m$ with $|x(\log
m)'|\le2$,
\begin{equation}\label{eq:ir15}
 \int_0^\infty m\varphi\,\Lambda\varphi\,dx\ge0 .
\end{equation}

\end{lemma}

\begin{proof} For $x>0$ the odd half-line formula is
\[
 \pi\Lambda\varphi(x)=\operatorname{pv}\int_0^\infty
 K(x,y)(\varphi(x)-\varphi(y))\,dy+\frac{2\varphi(x)}x,
 \qquad K=(x-y)^{-2}-(x+y)^{-2}\ge0 .
\]

This follows by splitting the usual kernel for $|D|$ at zero. Write $f=\sqrt m\,\varphi$. The
symmetrized integrand in the double integral, apart from $K/2$, is
\[
 f(x)^2+f(y)^2-2f(x)f(y)\cosh\!\left(\tfrac12\log\frac{m(x)}{m(y)}\right).
\]

It is bounded below by $-(f(x)^2+f(y)^2)((x/y+y/x)/2-1)$, by the slope bound. The negative
term is canceled exactly since
$K((x/y+y/x)/2-1)=2/(x+y)^2$ integrates in $y$ to $2/x$. This proves
\eqref{eq:ir15}.\end{proof}

\subsection{Justification on the critical logarithmic scale}\label{sec:ir2.4}

Choose smooth cutoffs $\chi_L$ supported in $[e^{-L},e^L]$ and equal to one
on $[2e^{-L},e^L/2]$. By rescaling fixed transitions we may assume that
$(x\partial_x)^j\chi_L$ is bounded uniformly in $L$ and $x$ for each $j$. Write
$u_L=\chi_L U$, $d_L=\mathcal S^{-1}u_L$. By Fourier duality on odd extensions,
\begin{equation}\label{eq:ir16}
 \int_0^\infty t\,d_L(t)D_h(t)\,dt
 =\frac1{2\pi}\int_0^\infty (\Lambda u_L)(x)W(x)\,dx .
\end{equation}

For instance $d_L$ is odd Schwartz, so $t d_L$ on the half-line vanishes quadratically at
zero. One can prove \eqref{eq:ir16} by first truncating the time integral for $\mathcal S D_h$
to $[\epsilon,R]$. These transforms are bounded by $C x^{1-a}$ uniformly, by integrating
$\min(xt,1)t^{a-2}$. The inverse transform of $\Lambda u_L$ is $t d_L$ on the positive
half-line, and $\Lambda u_L$ is $O(x)$ at zero and $O(x^{-3})$ at infinity by oddness. Thus
inversion, Fubini and dominated convergence apply.

We detail the cutoff errors. In \eqref{eq:ir16} the left side differs from
$\int_{e^{-L}}^{e^L}t D_g D_h\,dt$ by $O(1)$ uniformly in $L$. The right side differs from
$(2\pi)^{-1}\int \chi_L W\,\Lambda u_L$ by $O(1)$ as well. To see both bounds, decompose $U$
into smooth dyadic pieces on $x\asymp R$ with amplitude $O(R^{a-1})$ and corresponding
derivative bounds. The estimates hold also after multiplication by $\chi_L$ or $1-\chi_L$. A
piece contributes to $d_L$ or the discarded part of the inverse transform at most
\[
 C R^a\min(Rt,(Rt)^{-3}),
\]
by oddness and integration by parts. On the log scale, after division by $t^{-a}$ this is
summably localized at $Rt=1$, with a finite first log moment. Its sum over all pieces
represents $D_g$ on $t>0$ by distributional inversion. Since $|D_h|\le Ct^{a-2}$, the
discrepancy inside the log interval comes from the missing pieces near or beyond its reflected
ends, and outside it from the tails of the retained pieces. Integrating in $dt/t$ gives a
uniform bound. More explicitly, the sum of these tails is bounded by a constant times
$\exp(-c\,\mathrm{dist}(\log t,\{-L,L\}))$ after division by $t^{-a}$. For the other side,
$\Lambda$ applied to such a piece is bounded by
\[
 C R^{a-2}\min(x/R,(x/R)^{-3})
\]
by scaling the odd kernel formula (local smoothness controls the principal value). Normalize
by $x^{a-2}$ and use $|W|\le Cx^{1-a}$ in the same log-tail estimate. The discrepancy is
supported near or beyond the cutoff ends.

By \eqref{eq:ir14} and \eqref{eq:ir15} the cutoff frequency integral is nonpositive. Thus
$\int_0^\infty t D_gD_h\,dt<\infty$. Since $g_*\ge0$ and $g_c=b t^{-a}$, the difference of
powers gives
\[
 \int_0^\infty |t^a D_g(t)|^2\,\frac{dt}t<\infty .
\]

The function $y\mapsto e^{ay}D_g(e^y)$ has bounded derivative
by the power estimates in Section~\ref{sec:ir2.2}. Being square
integrable, it tends to zero at both ends. It follows that the
normalized dyadic amplitudes of $U$ and their fixed-order derivatives tend to zero at both
ends too. To verify this, rescale the time difference $T^aD_g(Tt)$ and use dominated convergence against odd
Schwartz tests, then the uniform frequency derivative bounds and local compactness for
$T^{a-1}U(x/T)$. Thus the two $O(1)$ errors above are actually $o(1)$. Indeed pieces near the
receding endpoints have vanishing normalized constants, and pieces a log distance $K$ from the
ends on the relevant side have total error $O(e^{-cK})$ by the same summations. Sending
$L\to\infty$ forces $\int t D_gD_h\le0$, proving equality of both solutions.

This proves, for the full family and with smooth local convergence,
\begin{equation}\label{eq:ir17}
 g_T(t)\to b t^{-a},\qquad
 M_T(x)\to b C_a x^{a-1},\qquad
 H_T(x)\to (b C_a)^{-1}x^{1-a}.
\end{equation}

\section{Matching the line to the thermal circle}\label{sec:ir3}

\subsection{A pressure bracket}\label{sec:ir3.1}

Use unit times and abbreviate
\[
 x_k=(2k+1)\pi,\quad [f]_k=\int_0^1 f(u)\sin(x_k u)\,du,\quad
 \lambda=\beta^{-a},\quad \mathcal V(y)=\beta^2 V(\lambda y),\quad f_\beta=\beta^a G_\beta.
\]

All sums below are over $k\ge0$, and all trial functions are real, symmetric on the unit
interval. The exact equation is
\begin{equation}\label{eq:ir18}
 [f_\beta]_k\big(\lambda x_k+[\mathcal V'(f_\beta)]_k\big)=1 .
\end{equation}

For bounded trials $f$ with $[f]_k>0$, $\lambda x_k+[\mathcal V'(f)]_k>0$, define
\[
 \begin{aligned}
 L(f)&=\sum_k\log\left(1+\frac{[\mathcal V'(f)]_k}{\lambda x_k}\right)
 -\frac12\int_0^1 \big(f\mathcal V'(f)-\mathcal V(f)\big),\\
 U(f)&=\sum_k D(\lambda x_k[f]_k)+\frac12\int_0^1\mathcal V(f),
 \qquad D(y)=y-1-\log y.
 \end{aligned}
\]

Then
\begin{equation}\label{eq:ir19}
 \begin{gathered}
 L(f)\le P(\beta)-\tfrac12\log2=L(f_\beta)=U(f_\beta)\le U(f),\\
 U(f)-L(f)=\sum_k D\big([f]_k(\lambda x_k+[\mathcal V'(f)]_k)\big).
 \end{gathered}
\end{equation}

Here the nonnegative sums may be infinite for general trials. The log series in $L$ converges
absolutely by Cauchy--Schwarz. To see the gap identity put
$A_k=[f]_k$, $B_k=[\mathcal V'(f)]_k$ and $u_k=\lambda x_k$.
The scalar identity
\[
 D(u_k A_k)-\log(1+B_k/u_k)
 =D\big(A_k(u_k+B_k)\big)-A_k B_k
\]
sums by Parseval, since $\sum_k A_k B_k=\frac12\int f\mathcal V'(f)$.
The gap vanishes for $f_\beta$ by \eqref{eq:ir18}, so both values
are finite there. Denote its corresponding coefficients by
$A_k^*,B_k^*$. The upper tangent for the logarithm gives
\[
 \sum_k\log\frac{u_k+B_k}{u_k+B_k^*}
 \le \sum_k A_k^*(B_k-B_k^*)
 =\frac12\int_0^1 f_\beta
       \big(\mathcal V'(f)-\mathcal V'(f_\beta)\big).
\]
Subtracting the interaction terms now gives
\begin{equation}\label{eq:ir20}
 L(f_\beta)-L(f)\ \ge\
 \tfrac12\int_0^1
 \big(\mathcal V(f_\beta)-\mathcal V(f)-\mathcal V'(f)(f_\beta-f)\big)
 \ \ge C\|f_\beta-f\|_q^q.
\end{equation}

The last constant is independent of $\beta$ because the $q$ term of $\mathcal V$ has fixed
coefficient and the scalar power Bregman difference for even $q$ dominates the $q$th power of
the increment. Indeed, set $z=y/h$ for an increment $h\ne0$ at $y$.
Dividing the difference for the monomial by $h^q$ gives
$(z+1)^q-z^q-qz^{q-1}$. It is strictly positive by strict convexity,
and tends to infinity as $|z|\to\infty$ for $q>2$. For $q=2$ it equals one. For the opposite
inequality, $u_kD'(u_k A_k^*)=-B_k^*$, so the summed lower tangent
for the series in $U$ cancels by Parseval against the tangent for its
integral.

For the pressure equality in \eqref{eq:ir19}, undo scaling in $L$ by setting $f=\beta^a G$.
The log terms are then $\log(1+\beta^2[V'(G)]_k/x_k)$ and the subtracted integral is
$\beta^2\int(GV'(G)-V(G))/2$. For $G=G_\beta$ the sine coefficients of $V'(G)$ are nonnegative
by \eqref{eq:ir9} and its product representation. Compare the maximal values at $\beta$ and
$\beta'$ by using each maximizer in the other's functional. The partial derivative at fixed
$G=G_\beta$ is
\[
 2\beta\sum_k[G_\beta]_k[V'(G_\beta)]_k
 -\beta\int_0^1(G_\beta V'(G_\beta)-V(G_\beta))
 =\beta\int_0^1 V(G_\beta).
\]

Difference quotients squeeze to this value by continuity and uniform convergence of the
partial derivatives on compact parameter intervals (Cauchy--Schwarz with $1/x_k$). At zero the
value is zero. This proves \eqref{eq:ir19} by \eqref{eq:ir10}.

\subsection{Conformal transforms}\label{sec:ir3.2}

Write
\[
 C(u)=b(\pi/\sin\pi u)^a,\qquad C_0(u)=b u^{-a}\quad (u>0\text{ for }C_0).
\]
For $0<p<2$ the sine integral on the circle is
\begin{equation}\label{eq:ir21}
 \left[(\pi/\sin\pi u)^p\right]_k
 = C_p(2\pi)^{p-1}
 \frac{\Gamma(k+(1+p)/2)}{\Gamma(k+(3-p)/2)} .
\end{equation}

Indeed at $k=0$ this is the beta integral for $\sin^{1-p}$ with duplication and reflection.
The ratio of successive values is $(2k+1+p)/(2k+3-p)$, obtained by integrating the derivative
of $\sin^{1-p}\theta\,\sin((2k+2)\theta)$ from zero to $\pi$ (the boundary terms vanish). Thus
$[C]_k[c_q C^{q-1}]_k=1$,
as the gamma ratios cancel. When $p\ge1$ the coefficients are taken against the vanishing
sine, which makes both endpoint singularities integrable.

\subsection{A trial function with vanishing defect}\label{sec:ir3.3}

For $0<u\le1/2$ set
\begin{equation}\label{eq:ir22}
 l(u)=\beta^a g(\beta u),\qquad f(u)=l(u)+C(u)-C_0(u),
\end{equation}
and reflect $f$ across $1/2$. In formulas involving the line, $l$ retains its definition on
\emph{all} $u>0$. The correction $d_0=C-C_0$ is nonnegative and has bounds $|d_0^{(j)}(u)|\le
C_j u^{2-a-j}$. Define
\[
 A^0_k=M_\beta(x_k),\quad B^0_k=H_\beta(x_k),\qquad
 A_k=[f]_k,\quad B_k=[\mathcal V'(f)]_k,
\]
where $M_\beta,H_\beta$ mean the line rescalings of Section~\ref{sec:ir2.2} with $T=\beta$. In
particular $A^0_k(\lambda x_k+B^0_k)=1$ and $\mathcal V'(l(u))=\beta^{2-a}V'(g(\beta u))$.

For $\beta\ge1$ we claim
\begin{equation}\label{eq:ir23}
 |A_k-A^0_k|\le C x_k^{-2},\qquad
 |B_k-B^0_k|\le C x_k^{-1-a}.
\end{equation}

We include the endpoint details. In each difference subtract the line tail from $1/2$ to
infinity. For either line function the tail is $O(x_k^{-2})$ by two integrations by parts,
since $\cos(x_k/2)=0$ and the derivatives have integrable tails. On the half segment the
corrections for $f$ and for $\mathcal V'(f)$ have differentiated bounds of power $2-a$ and
$a$, respectively. For the latter expand the powers in $\mathcal V'$. Each term has the form
$c_r\beta^{-a(r-q)}y^{r-1}$, and at least one factor in the difference is $d_0$. For $l$ use
$|l^{(j)}|\le C_j u^{-j}(u+\beta^{-1})^{-a}$ (also at $u<\beta^{-1}$ by the Laplace integral),
and absorb the $r-q$ surplus factors by the prefactor. This yields $u^{2-a}\,u^{-a(q-2)}=u^a$,
with $u^{-j}$ per derivative. For $0<p<1$ a function with bounds of power $p$ contributes
$O(x_k^{-1-p})$ by splitting at $1/x_k$ and integrating by parts twice on the rest. For $p>1$
the second derivative is integrable, yielding $O(x_k^{-2})$. At $a=1$ the correction $d_0$
itself is smooth at zero, but a bound on a second derivative of power $-1$ for the nonlinear
correction would only give a logarithm. In that case use three integrations by parts on the
rest, where the third derivative bound $O(u^{-2})$ gives $O(x_k^{-2})$ after division by $x_k^3$.
This proves \eqref{eq:ir23}.

For each fixed $k$, by \eqref{eq:ir17} and dominated convergence against the sine,
\begin{equation}\label{eq:ir24}
 (A_k,B_k)\longrightarrow ([C]_k,[c_q C^{q-1}]_k),\qquad
 (A^0_k,B^0_k)\longrightarrow (b C_a x_k^{a-1},(b C_a)^{-1}x_k^{1-a}).
\end{equation}
In the nonlinear term use $\mathcal V'(f)\le C u^{a-2}$ on the half segment. From
\eqref{eq:ir12} and the large frequency estimates,
\[
 \frac1{A^0_k}\le C(x_k^{1-a}+\lambda x_k),\qquad
 A^0_k\le C x_k^{a-1}.
\]
Therefore
\begin{equation}\label{eq:ir25}
 \left|\frac{A_k-A^0_k}{A^0_k}\right|\le C(x_k^{-1-a}+\lambda/x_k),
 \qquad |(B_k-B^0_k)A^0_k|\le C x_k^{-2}.
\end{equation}

These bounds for large $k$ and \eqref{eq:ir24} for the finitely many other modes verify
admissibility of the trial for all sufficiently large $\beta$. The argument of $D$ in
\eqref{eq:ir19} is the product of one plus each of the two relative errors in \eqref{eq:ir25}.
It converges to one for fixed $k$ by \eqref{eq:ir21}, and for large $k$ its deviation from one
is $O(x_k^{-1})$ uniformly. As $D$ is quadratic at one, dominated convergence gives
\begin{equation}\label{eq:ir26}
 P(\beta)-\tfrac12\log2=L(f)+o(1),\qquad \|f-f_\beta\|_q=o(1).
\end{equation}

In particular \eqref{eq:ir22} and \eqref{eq:ir17} give convergence to $C$ in $L^q$ on compact
interior subintervals. Convexity and positivity of $f_\beta$ by \eqref{eq:ir9} give uniform
convergence on smaller compact intervals, since interior values are bounded by local averages
and interior slopes by adjacent secants. The same representation gives $|f_\beta(z)|\le
f_\beta(\Re z)$ in the open strip, so local holomorphic convergence follows from normal
families. This proves \eqref{eq:ir3}.

\section{The entropy constant}\label{sec:ir4}

We evaluate the two pieces of $L(f)$ separately. We subtract the line contribution before taking the conformal limit to keep both
ultraviolet terms finite.

\subsection{Interaction}\label{sec:ir4.1}

Write $\mathcal W(y)=y\mathcal V'(y)-\mathcal V(y)$, $W_0(y)=y V'(y)-V(y)$. Then
\begin{equation}\label{eq:ir27}
 \frac12\int_0^1\mathcal W(f)
 =\beta\int_0^\infty W_0(g(t))\,dt+o(1).
\end{equation}

Indeed the line integral is exactly $\int_0^\infty\mathcal W(l(u))\,du$. On $0<u\le1/2$ the
difference of integrands is uniformly bounded, by the same power estimates as in
\eqref{eq:ir23}, now $u^{2-a} u^{-a(q-1)}=1$. On $u>1/2$ the line tail is dominated by $C
u^{-2}$. Only the $q$ term survives in the pointwise difference. Up to the common constant
$(1-1/q)c_q b^q$ its integral is
\[
 \int_0^{1/2}\left(\frac{\pi^2}{\sin^2\pi u}-\frac1{u^2}\right)\,du
 -\int_{1/2}^\infty\frac{du}{u^2}=0
\]
by the cotangent primitive. This proves \eqref{eq:ir27} without any rate in \eqref{eq:ir17}.

\subsection{Determinant}\label{sec:ir4.2}

For the difference of log sums from the line use the second estimate of \eqref{eq:ir25}, which
is absolutely summable, and \eqref{eq:ir24}. We obtain
\begin{equation}\label{eq:ir28}
 \sum_k\log\frac{\lambda x_k+B_k}{\lambda x_k+B^0_k}
 \longrightarrow -\sum_{k\ge0}\log\frac{[C]_k}{b C_a x_k^{a-1}}
 =:-R(d).
\end{equation}

For the line log sum put $J(v)=-\log(v M(v))$. It is integrable on $(0,\infty)$ since $J=O(v^{-2})$
at infinity by \eqref{eq:ir11}, and at zero \eqref{eq:ir17} gives
$J(v)=-a\log v-\log(b C_a)+o(1)$.
Moreover $|J''(v)|\le C/v^2$ by the Stieltjes derivative estimates. Consequently
\begin{equation}\label{eq:ir29}
 \sum_k\log\frac{\lambda x_k+B^0_k}{\lambda x_k}
 =\sum_k J(x_k/\beta)
 =\frac{\beta}{2\pi}\int_0^\infty J(v)\,dv-\frac a2\log2+o(1).
\end{equation}

To verify the constant, on each cell $[k,k+1]$ compare the midpoint value of $J(2\pi y/\beta)$
with its integral. For $k\ge1$ the difference is bounded by $C/k^2$ and tends to that of
$-a\log y$. The first cell has the same limit by the small-$v$ expansion. Sum and use
$\sum_{k=0}^{n-1}\log(k+1/2)-\int_0^n\log y\,dy\to(\log2)/2$
from Stirling's formula.

By \eqref{eq:ir21},
\[
 R(d)=\sum_{k=0}^\infty
 \left\{\log\Gamma(k+1/2+d)-\log\Gamma(k+3/2-d)
 +(1-2d)\log(k+1/2)\right\}.
\]

This converges with its derivative uniformly for $0\le d\le1/2$ by Stirling's expansion with
cancellation of the first inverse power (the gamma offsets relative to $k+1/2$ sum to one). To
be explicit, $R(0)=0$ by recurrence, and with $\psi=(\log\Gamma)'$, $z=1/2+d$, the derivative
partial sums are
$\sum_{k<n}(\psi(k+z)+\psi(k+2-z)-2\log(k+1/2))$.
Use
\[
 \sum_{k<n}\psi(k+z)=(n+z-1)\psi(n+z)-(z-1)\psi(z)-n
\]
and $\psi(n+z)=\log n+(z-1/2)/n+O(n^{-2})$. The limit is
\[
 1-\log2+(1-z)(\psi(z)-\psi(2-z))
 =-\log2+\pi(\tfrac12-d)\tan(\pi d),
\]
where the last equality uses reflection and recurrence, with value at $d=1/2$ by continuity.

Combining \eqref{eq:ir26}--\eqref{eq:ir29}, the coefficient of $\beta$ is necessarily $e$ by
Section~\ref{sec:ir1.4}, and the constant term is
\[
 \tfrac12\log2-d\log2-R(d)
 =\tfrac12\log2-\int_0^d\pi(\tfrac12-x)\tan(\pi x)\,dx .
\]
At $d=1/2$ the sum for $R$ vanishes termwise, hence the constant vanishes. Strict monotonicity
in $d$ gives positivity for all $q>2$.

\subsection{Entropy and the number of states}\label{sec:ir4.3}

By convexity and \eqref{eq:ir1}, comparison with secants on $[\beta/2,\beta]$ and
$[\beta,2\beta]$ gives $\beta(P'(\beta)-e)\to0$. Thus $P-\beta P'\to s_q$ as stated. To see
\eqref{eq:ir2}, let $n_N(\epsilon)$ denote its count and $Z'_N(\beta)=e^{\beta E_{\min}}Z$.
Almost surely $N^{-1}\log Z'_N(\beta)\to P(\beta)-\beta e$. The upper bound follows from
$n_N(\epsilon)\le e^{\beta N\epsilon} Z'_N(\beta)$, taking $\epsilon\downarrow0$ before
$\beta\to\infty$. Conversely
\[
 Z'_N(\beta)\le n_N(\epsilon)+2^{N/2} e^{-\beta N\epsilon}.
\]

For each fixed $\epsilon>0$ take $\beta$ so large that the last exponent is negative. Since
$P(\beta)-\beta e\ge s_q$ by convexity and the limiting slope, the lower bound follows. This
proves Theorem~\ref{th:ir}. \hfill$\Box$

\part{Thermal growth and the chaos bound}

\section{Analytic propagation of the scaled response}\label{sec:ch1}

Assume $q\ge4$ throughout Part II. The leading Wick law gives zero for
the unscaled expression in \eqref{eq:obs} at distinct sites. To study
the surviving term, we first control the derivatives of $C_N$ itself.

Write $\E_p$ for disorder expectation with density $Z^p/\E Z^p$ for $p=0,1,2$. We first work
under $\E_1$. For a word at time zero with derivatives $\partial_t^k
X[t]|_{t=0}=(i\,\mathrm{ad}_H)^k X$, we use the following consequences of
Section~\ref{sec:ir1.1}.

\begin{itemize}
\item In a trace with fixed thermal arcs (nonnegative real lengths totaling $\beta$), divided by $\E
Z$ after disorder expectation, a fixed number of bare single-site fields with total derivative
order $m$ cost at most $C^{m+1}m!$. The same holds for two such traces with denominator $\E
Z^2$. For different labels, if the expansion requires the supports grown from them to meet,
the cost has an additional $1/N$. A diagonal term in a double label average already has weight
$1/N$.
\item The constants can be chosen exponential in $m$ apart from the factorial even with the saving.
Indeed each nonzero nested commutator inserts an even interaction meeting an existing label.
In partial Gaussian pairings of the explicit coefficients, each new size-$r$ interaction
(first occurrence in a pair or singleton) costs $O(N^{1-r})$ from its variance. A singleton
differentiates the thermal exponentials, costing at most $2\beta$ per derivative for two
traces. The $O((1+m)N^{r-1})$ choices are reduced to $O((1+m)^2N^{r-2})$ at a first contact
with the other label tree. A paired second occurrence is forced, and cannot make first contact
since its set already had to meet the support where it is used. The possible choices of the
first contact add only a polynomial in $m$. For $k$ pairs the partial pairing count is at most
$2^m m^k$ with only $m-k$ new interactions, giving the stated bound. All remaining bare traces
are bounded by $Z$ each by Hölder. For an anticommutator of odd derivative fields, disjoint
supports cancel \emph{before} Gaussian integration.

\end{itemize}

\subsection{A boundary estimate for all derivatives}\label{sec:ch1.1}

The undifferentiated quartic estimate follows at the original
disorder law from the Poisson average and double-average defect in
\cite{MLD}. The weight there is proportional to
$\operatorname{sech}(2\pi t/\beta)$, comparable to
$e^{-2\pi |t|/\beta}$. We also use their boundary normal derivative
argument for commuting spin probes. Here our probes depend on $H$,
and the boundary defect at the origin can be nonzero. We will subtract
this value and control the negative part of the remainder locally.

For any integer $m\ge0$ give equal weights to the $2N$ Hermitian probes
\[
 B_i=\chi_i,\qquad B_{N+i}=\frac{(i\,\mathrm{ad}_H)^m\chi_i}{L^m m!}.
\]

We choose $L=L_\beta$ large, independent of $m,N$. Denote the double probe average by an
overbar over $a,b$ and the single average by the same symbol as appropriate. For each sample
let $y=\rho^{1/4}$, $h=\beta/4$, $J=\overline{B_a R B_a}$ and set
\[
 \begin{aligned}
 F(z)&=-\overline{\Tr\big(yB_a[z]yB_b yB_a[z]yB_b\big)},\\
 T(t)&=\Tr\big(J[t]J\big),\\
 Q(t)&=\overline{\Tr\big(R\{B_a[t],B_b\}R\{B_a[t],B_b\}\big)} .
 \end{aligned}
\]

As in the double-average argument of Ma, Li and Deng~\cite{MLD}, $F$ is real on the real axis,
bounded on the closed strip $|\Im z|\le h$ at fixed sample, and on its upper edge with
$X=B_a[t]B_b$ one has
\begin{equation}\label{eq:ch2}
 F(t+ih)=-\overline{\Tr(RXRX)},\quad
 T(t)=\overline{\Tr(RXRX^*)},\quad
 T(t)-\Re F(t+ih)=Q(t)/2 .
\end{equation}

Here $T(t)\le T(0)$ by Hilbert--Schmidt Cauchy--Schwarz. At fixed size, traces and derivatives are
integrable by Gaussian tails, uniformly in real translations on the strip for fixed $N,m$,
since the translations are unitary. Put
\[
 u(z)=\E_1[T(0)-\Re F(z)],\qquad b(t)=u(t+ih),\qquad c(t)=\E_1 Q(t).
\]

The bounded harmonic function $u$ has boundary values $b$ on both edges. We claim
\begin{equation}\label{eq:ch3}
 b(t)\ge c(t)/2\ge0,\qquad b(0)=c(0)/2,\qquad
 b(0)+|\partial_\eta u(i(h-\eta))|_{\eta=0}\le C/N .
\end{equation}

Indeed $c(0)$ has the overlap saving just described. For the normal derivative note that
$T(t)-F(t+ih)=\overline{\Tr(R X R\{B_a[t],B_b\})}$.
The imaginary part of its derivative at zero controls the normal derivative by
Cauchy--Riemann, since $T$ is real. Every term still contains a graded overlap at equal time.
More generally
\begin{equation}\label{eq:ch4}
 |c^{(k)}(0)|\le C^{k+1}k!/N.
\end{equation}

To make the estimates uniform in $m$, suppose $p\le4$ derivative probes occur in a term. Use
$(pm+k)!/(m!^p k!)\le (p+1)^{pm+k}$ and take $L$ large, absorbing the Leibniz factors in
$C^{k+1}$. For fixed $N,m$ the averaged real-time function is analytic (the Gaussian integrals
converge on bounded complex sets). It is even by swapping the probes and time translation.
Thus for some fixed $r_0>0$,
\[
 b(t)-b(0)\ge -C t^2/N \quad(|t|\le r_0),\qquad
 c(t)\le C/N \quad(|t|\le r_0).
\]

To use this quadratic remainder put $W=2h$. The strip Poisson kernel at distance $\eta$ from
an edge, summing the two edges with identical data, is
\[
 p_\eta(t)=\frac{\sin(\pi\eta/W)}{2W}
 \left(\frac1{\cosh(\pi t/W)-\cos(\pi\eta/W)}
 +\frac1{\cosh(\pi t/W)+\cos(\pi\eta/W)}\right).
\]

It has integral one. Subtract $b(0)$ in the Poisson formula at $i(h-\eta)$ and divide by
$\eta$. The integral over $|t|\le r_0$ is bounded below by $-C/N$, since $t^2 p_\eta(t)/\eta$
is bounded there for small $\eta$. Outside, use $b(t)-b(0)\ge c(t)/2-C/N$ and
$p_\eta(t)/\eta\asymp_\beta e^{-2\pi |t|/\beta}$ there (constants also depend on $r_0$).
Equation \eqref{eq:ch3} implies
\[
 \int_{\mathbb R} e^{-2\pi |t|/\beta}c(t)\,dt\le C/N.
\]

Keep just the nonnegative terms with source $B_{N+i}$ and target $B_j$ for distinct labels.
Permutation symmetry after averaging gives, with $K^{(m)}=\partial_t^m K_{ij}$,
\begin{equation}\label{eq:ch5}
 N\E_1\int_{\mathbb R}e^{-2\pi |t|/\beta}
 \|\rho^{1/4}K^{(m)}(t)\rho^{1/4}\|_2^2\,dt
 \le C L^{2m}(m!)^2 .
\end{equation}

In particular one-dimensional Sobolev on enlarged bounded intervals, followed by
Cauchy--Schwarz for the two factors of $C_N$, gives on each rectangle $I^2$
\begin{equation}\label{eq:ch6}
 \E_1\sup_{t,u\in I}|\partial_t^m\partial_u^n C_N(t,u)|
 \le C_I L_1^{m+n}m!n!.
\end{equation}

Here $L_1$ absorbs the $(m+1),(n+1)$ losses, uniformly on fixed intervals.

\subsection{Removing the partition weight}\label{sec:ch1.2}

Since $q\ge4$, \eqref{eq:gradient} yields
$\|\nabla_J\log Z\|^2\le C_\beta/N$. Gaussian concentration gives $\log\E Z-\E\log
Z=O_\beta(1/N)$, and outside a set of probability $O(e^{-c_\beta\sqrt N})$ one has $Z/\E
Z=1+O_\beta(N^{-1/4})$. The laws with weights $p=0,1,2$ are asymptotically equivalent in total
variation, with exponentially small exceptional probabilities of the same type under each tilt
by Cauchy--Schwarz. In particular once convergence in probability is proved under one tilt it
holds for all. For the means of the undifferentiated $C_N$ we can transfer from $p=1$ to $p=0$
uniformly on compact rectangles using \eqref{eq:ch6}, the relative error on the good set and
the crude deterministic bound $|C_N|\le N$ on the exceptional set.

\section{The retarded ladder from marked paths}\label{sec:ch2}

Use the unit-time covariance $G_\beta$ of Theorem~\ref{th:ir} and define for real $t$
\[
 r(t)=G_\beta(it/\beta)+G_\beta(-it/\beta),\qquad
 l(t)=G_\beta(1/2+it/\beta),\qquad
 w(t)=\sum_{p\in\mathcal R} c_p(p-1)l(t)^{p-2}.
\]

Here $r(0)=1$. Both $r$ and $l$ are real even and real analytic. Both are Fourier transforms of
positive measures, by \eqref{eq:ir9}. Analyticity along real time follows from the exponential
spectral moments in Section~\ref{sec:ir1.2}. For $t,u\ge0$ put
\begin{equation}\label{eq:ch7}
 \begin{aligned}
 F_0(t,u)&=r(t)r(u),\\
 F_{n+1}(t,u)&=\int_0^t\!\!\int_0^u
 r(t-s)r(u-v)w(s-v)F_n(s,v)\,dv\,ds .
 \end{aligned}
\end{equation}

We shall prove $C_\beta(t,u)=\sum_{n\ge1}F_n(t,u)$. The source $F_0$ is excluded because the
sites are distinct. In particular the coefficient of $tu$ comes
entirely from $F_1$ and equals $\sum_p c_p(p-1)l(0)^{p-2}$. The series and its analytic extension converge locally because the ordered
integration volumes give a bound $C^{n+1}|tu|^n/(n!)^2$ on sufficiently small complex
neighborhoods of compact real rectangles, taking the segments of integration straight. Each
summand is positive semidefinite as a kernel of $(t,u)$ by the positive definiteness of $w$,
multiplication and the two equal real integral transforms.

\subsection{A marked-path identity for Taylor coefficients}\label{sec:ch2.1}

Fix Taylor orders in the two variables at zero. A \emph{path} of length $n\ge1$ consists of
distinct sites $v_0=i,v_1,\ldots,v_{n-1},v_n=j$ and sets $A_k=\{v_{k-1},v_k\}\cup P_k$, $1\le
k\le n$, with $|A_k|=p_k\in\mathcal R$. All side labels in the $P_k$ are distinct from one
another and from the path sites. For this path $\gamma$ write
\[
 K^\gamma(t)=\left(\prod_{k=1}^n\partial_{g_{A_k}}\right)K_{ij}(t),
\]
where only the real-time evolution is differentiated, never the thermal factors. For either
$p=1$ or $p=2$, we have the following identity coefficient by coefficient
in the Taylor expansion at the origin
\begin{equation}\label{eq:ch8}
 \E_p C_N(t,u)=
 N\sum_\gamma\left(\prod_{k=1}^n\sigma_{A_k}^2\right)
 \E_p\Tr\!\left(R K^\gamma(t)R K^\gamma(u)\right)
 +O(N^{-1}) .
\end{equation}

Only lengths bounded by both orders contribute. For $p=2$ the unused partition factor is a
spectator trace.

Expand the two differentiated
real-time words at zero. Each rail (one of the two anticommutators) is a sum of nested
commutator strings of interactions, rooted at $i$. Retain only nonzero strings. To survive the
final anticommutator with $\chi_j$ the odd monomial must contain $j$. Thus the support graph
of \emph{each} rail joins $i$ to $j$. Apply the partial Gaussian pairing expansion of
Section~\ref{sec:ch1} to the explicit coefficients. Make one slot for each pair and one for
each unpaired occurrence, labeled by its interaction set. Each slot supplies its variance, and
singles differentiate the exponentials. Draw the bipartite incidence graph of the slots and
their site labels, with one edge from a slot to each of its sites. The graph is connected
since every rail is rooted at $i$. If there are $s$ slots, $v$ distinct site labels and slot
sizes $p_e$, the contribution of this incidence pattern, summed over free labels, is at most a
constant times
\begin{equation}\label{eq:ch9}
 N^{v-2-\sum_e(p_e-1)}=N^{-1-b},\qquad
 b=\sum_e p_e-s-v+1 .
\end{equation}

Here $b$ is the cycle rank. Figure~\ref{fig:paths} shows the two ranks
which contribute to the first two moments. There are only finitely many patterns for fixed orders. Site
labels introduced in thermal differentiations belong to the singleton slots already counted.
Repeated sets in different slots are allowed and increase the cycle rank.

In a tree there is a unique incidence path from $i$ to $j$. Every slot on it must occur in
each rail, hence is a Gaussian pair joining the two rails. Its remaining sites are private
side labels of this path. Mark those paired slots. Conversely fixing a path and forcing one
pairing of the specified set across the rails for each path edge is achieved by
differentiating each rail once per marked coupling and multiplying by the variances. By the product rule each derivative selects one explicit occurrence. The partial pairings of all
unmarked occurrences, with singles acting on the thermal exponentials, are exactly their
original Gaussian integral. Thus the right side of \eqref{eq:ch8} counts each tree term once.
The terms with a cycle, on either side, are $O(N^{-1})$ after the outside $N$ by
\eqref{eq:ch9}, even allowing the bounded number of ways to mark at fixed orders. This proves
\eqref{eq:ch8}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,
  site/.style={circle,draw,fill=white,inner sep=2pt},
  slot/.style={rectangle,draw,fill=MidnightBlue,inner sep=2.5pt},
  side/.style={thin,black!65}]
\draw[MidnightBlue,line width=1.4pt] (0,0)--(5,0);
\foreach \x in {1.25,3.75}{
 \draw[side] (\x,-.85) node[site]{} -- (\x,.85) node[site]{};
 \node[slot] at (\x,0){};
}
\node[site,label=left:$i$] at (0,0){};
\node[site,label=below:$v_1$] at (2.5,0){};
\node[site,label=right:$j$] at (5,0){};
\node at (2.5,-1.55){One path, $b=0$};
\begin{scope}[shift={(7,0)}]
\foreach \s in {1,-1}{
 \draw[MidnightBlue,line width=1.4pt] (0,0)--(1.25,\s*.64)--(3.75,\s*.64)--(5,0);
 \node[site] at (2.5,\s*.64){};
 \foreach \x in {1.25,3.75}{
  \draw[side] (\x-.35,\s*1.14) node[site]{} -- (\x,\s*.64) -- (\x+.35,\s*1.14) node[site]{};
  \node[slot] at (\x,\s*.64){};
 }
}
\node[site,label=left:$i$] at (0,0){};
\node[site,label=right:$j$] at (5,0){};
\node at (2.5,-1.55){Two paths, $b=1$};
\end{scope}
\end{tikzpicture}
\caption{Leading incidence graphs for quartic interactions. Circles are
sites and squares are Gaussian slots. Each marked path carries two
rails. The side sites on different paths are disjoint. Further tree
branches, summed in the thermal words, are omitted.}
\label{fig:paths}
\end{figure}

\subsection{Evaluating a marked path}\label{sec:ch2.2}

At any fixed path with its labels fixed, unscaled Wick convergence applies to the thermal
words left in \eqref{eq:ch8}. Only fixed-order coefficients at zero are being extracted here.
The ordinary Duhamel formula, differentiating the distinct couplings on a single rail, gives a
sum over permutations $\pi$ of
\begin{equation}\label{eq:ch10}
 i^n\int_{t>s_1>\cdots>s_n>0}
 \left\{\big[W_{A_{\pi(n)}}[s_n],\,\ldots,
 [W_{A_{\pi(1)}}[s_1],\chi_i[t]]\ldots\big],\,\chi_j\right\}
 \,d\mathbf s .
\end{equation}

The brackets are nested commutators with the last time outermost. The thermal expectation of
the two rails puts their real-time words at Euclidean separations $\beta/2$. For fixed times
the expectation of every individual word converges by \eqref{eq:ir10a}. This also holds under
the above tilts, by Section~\ref{sec:ch1.2} and boundedness of these traces. For any fixed
number of derivatives with respect to the time parameters the annealed expectations of the
words are uniformly bounded on compact real sets, by the counting argument of
Section~\ref{sec:ch1} applied with complex exponential lengths of nonnegative real part (in
the second tilt include the spectator trace). Thus convergence also holds coefficientwise by
compactness of derivatives. Equivalently, rescale the ordered simplices in \eqref{eq:ch10} to
unit size before differentiating.

In the limiting Wick words, different site fields anticommute even at different times, and the
anticommutator of same-site fields on one rail is the scalar $r(t-s)$. These rules hold inside
any such word by adding the two Wick expansions with the adjacent fields reversed. All
pairings except their mutual pairing cancel. Consequently in \eqref{eq:ch10} the only
surviving order is the path order $1,\ldots,n$. The first commutator contracts the old root
field with the copy at time $s_1$, producing $r(t-s_1)$ and the other $p_1-1$ fields. At every
step there is one shared site, the active endpoint, and all other fields of the new
interaction are fresh. Commuting the even product through the older odd word replaces that
shared field by the new ones, with one scalar $r(s_{k-1}-s_k)$. The final anticommutator
removes $j$ with scalar $r(s_n)$. Up to a fixed phase the remaining fields are exactly the
side labels, once each, at their path times. All these reductions take place inside the limiting trace.

Write $m=\sum_k(p_k-2)$ for the number of side fields. The phase is $\pm i^{n+\sum p_k/2}$,
the same on the two rails, whose square is $(-1)^{m/2}$. The unique Wick pairing of the two
identical lists of side labels has crossing sign $(-1)^{m(m-1)/2}=(-1)^{m/2}$. Hence the signs
cancel. Writing $s'_k$ for the second rail's time at step $k$, we
obtain the factor $\prod_k l(s_k-s'_k)^{p_k-2}$. The normalization
uses $\chi_i^2=1/2$ and $r(0)=1$.

For prescribed sizes the number of paths is
$(N-2)_{\sum_k(p_k-1)-1}/\prod_k(p_k-2)!$ using a falling factorial. Its product with
$N\prod_k\sigma_{A_k}^2$ tends to $\prod_k c_{p_k}(p_k-1)$. All paths with given sizes have
equivalent expectations by signed relabeling, the orientation signs occurring twice. Summing
over sizes gives exactly \eqref{eq:ch7}. We have proved convergence of all mean Taylor
coefficients at zero to those of $\sum_{n\ge1}F_n$.

\subsection{The second moment and the unique cycle}\label{sec:ch2.3}

Take the product of two Taylor coefficients of $C_N$, under $\E_2$ so the two trace
denominators are canceled. The coefficients are real by Hermiticity and cyclicity. Now there
are four rails and an outside $N^2$. Each still must connect $i$ to $j$, and \eqref{eq:ch9}
still holds. A tree is impossible since a slot on its unique path would have to occur in four rails
although a slot has at most two occurrences. Terms with $b\ge2$ give $O(N^{-1})$ after
scaling.

In a connected unicyclic incidence graph, a site off the cycle would force some common slot on
every route to the other site, unless the sites agree. More explicitly, if either endpoint is
off the cycle then either the unique simple path is forced or its approach to the cycle forces
an interaction slot. This also excludes the case of attachment directly to a slot on the
cycle. Thus both sites lie on the cycle and there are exactly two internally disjoint routes.
Each must be used by two rails, exhausting every cycle slot as a pair. No additional rail can
use even one such slot. The two paths have disjoint side sites away from their common
endpoints, since any other contact adds a cycle.

Partition the four labeled rails into two pairs. For each pair mark a route as in
Section~\ref{sec:ch2.1}, ordering the two pairs for enumeration by their first rail. Sum over
paths disjoint except for $i,j$, weighting by their variances and differentiating the
corresponding rails. This counts each unicyclic term once, all additional cyclic contributions
again costing $O(N^{-1})$. For fixed path sizes the leading counting factor is the product of
the two previous ones, since avoiding finitely many extra labels changes the asymptotic by a
factor tending to one. The two traces of the marked expressions have deterministic Wick limits
in probability even under the tilt, so their bounded word products converge in expectation.
Derivatives at zero follow by the same two-trace compactness argument as before.

For the partition pairing the two rails within each trace, this gives the product of the
limiting coefficients. In either cross-trace partition each trace is left with the side labels
of two disjoint routes, each occurring only once. Each path has side labels since all orders
are at least four. The Wick value of that trace is therefore zero. This proves vanishing
variance under $\E_2$, and hence convergence in probability of the coefficients under all
three laws.

\subsection{Global conclusion for the ladder}\label{sec:ch2.4}

Estimate \eqref{eq:ch6} propagates convergence of every fixed derivative at zero to any point
in a compact rectangle. For example along either coordinate use Taylor expansion in steps of
length $<1/(2L_1)$. For a fixed derivative the expected supremum of the remainder is bounded
by a constant times a polynomial in the Taylor order times $2^{-\text{order}}$. First let
$N\to\infty$ in each finite Taylor sum and then increase the order. This works for the means
and in probability under $\E_1$. The limiting series is analytic by \eqref{eq:ch7}, so the
step size can also be reduced to stay within its local disks. Finitely many steps suffice on
compacts. The expected suprema of first derivatives give uniformity by a finite net. By
Section~\ref{sec:ch1.2} we obtain, for the original disorder law,
\begin{equation}\label{eq:ch11}
 C_\beta(t,u)=\sum_{n\ge1}F_n(t,u),\qquad
 \int_0^\infty e^{-2\pi t/\beta} C_\beta(t,t)\,dt<\infty.
\end{equation}

The integral follows from \eqref{eq:ch5} with $m=0$ and Fatou's
lemma applied to the means under $\E_1$. This critical-weight
integrability will give strictness of the chaos bound at every finite temperature.

\paragraph{A lower bound on the crossing time.}
Apply the global one-dimensional Sobolev inequality to
$\sqrt{N}e^{-\pi|t|/\beta}\rho^{1/4}K_{ij}(t)\rho^{1/4}$ using \eqref{eq:ch5} for $m=0,1$. It
gives $\E_1\sup_t e^{-2\pi |t|/\beta} C_N(t,t)\le C$. Thus for any $a_N\to\infty$ with
$a_N<\log N$, the unscaled squared anticommutator tends to zero in probability uniformly up to
$\beta(\log N-a_N)/(2\pi)$, by Markov's inequality and Section~\ref{sec:ch1.2}.
For the pure quartic model this window also follows from the Poisson
defect proof of \cite{MLD}. In their crossing bound
$2e^{-N}+C N^{-\epsilon}$ the constant is independent of $\epsilon$,
so one may take $\epsilon=a_N/\log N$.

\section{Thermal spectral regularity}\label{sec:ch3}

All statements in this and the next section concern the limiting functions at a fixed
$\beta>0$. Denote by $\mu$ the \emph{even} probability on $\mathbb R$ obtained by symmetrizing
the nonnegative energy measure in \eqref{eq:ir9}. Define
\[
 \begin{aligned}
 \eta(dx)&=\frac{\mu(dx)}{2\cosh(\beta x/2)},&
 \zeta&=\sum_p c_p\eta^{*(p-1)},\\
 \nu(dx)&=2\cosh(\beta x/2)\,\zeta(dx),&
 \omega&=\sum_p c_p(p-1)\eta^{*(p-2)} .
 \end{aligned}
\]
A convolution power is indicated by a superscript $*k$. Use Fourier transform of measures
$\widehat\alpha(t)=\int e^{-itx}\,d\alpha(x)$. Directly
\[
 r=\widehat\mu,\qquad l=\widehat\eta,\qquad w=\widehat\omega,\qquad
 G_\beta(u)=\int e^{(1/2-u)\beta x}\,d\eta(x).
\]
In particular $\nu$ is finite (the tilted products are integrable). For $\Re z>0$ set
\[
 M(z)=\int_0^\infty e^{-zt}r(t)\,dt
 =\int\frac{d\mu(x)}{z+ix},\qquad
 \Sigma(z)=\int\frac{d\nu(x)}{z+ix}.
\]

\paragraph{Half-plane identity.} One has
\begin{equation}\label{eq:ch12}
 M(z)(z+\Sigma(z))=1 \qquad(\Re z>0).
\end{equation}
Indeed this holds at the positive fermionic frequencies $z=(2k+1)\pi/\beta$ by \eqref{eq:ir8}
and the product representation. The difference from one divided by $1+z$ is bounded
holomorphic on each half-plane $\Re z>\epsilon>0$. Its real zeros violate the Blaschke
condition. Indeed $\sum_k v_k/(1+v_k^2)=\infty$, and translating the
boundary to $\Re z=\epsilon$ leaves the divergence unchanged. Thus the
difference vanishes identically.

\paragraph{Integrability.} We claim $l\in L^q(\mathbb R)$ and $\omega$ has an $L^2$ density.
Put $P_s(x)=s/(s^2+x^2)$, $0<s\le1$. By \eqref{eq:ch12}
\[
 (P_s*\mu)(x)(P_s*\nu)(x)
 =\Re M(s+ix)\,\Re\Sigma(s+ix)\le1,
\]
since $\Re M/|M|^2=s+\Re\Sigma$. After tilting both measures we obtain the integrable bound
\begin{equation}\label{eq:ch13}
 \int_{\mathbb R}(P_s*\eta)(P_s*\zeta)\,dx\le C_\beta .
\end{equation}
Indeed in both convolutions restrict first to $|x-y|\le1$. The product there is bounded by
$C_\beta e^{-\beta |x|}$ by the preceding inequality. Each discarded kernel has sup norm at
most one, and either full convolution has uniformly bounded $L^1$ norm. Retaining just the $q$
term of the positive measure $\zeta$ in \eqref{eq:ch13} and using Plancherel gives
$\int e^{-2s|t|}l(t)^q\,dt\le C_\beta$. This proves the claim on $l$ by monotone convergence.
Since $2(p-2)\ge q$ for all the orders, $w\in L^2$ and $\omega$ has an $L^2$ density by
Plancherel. Likewise $\zeta$ has an $L^2$ density, so $\nu$ is locally $L^2$ and absolutely
continuous.

We also need an absence of missing spectral intervals. We give details to avoid a regularity
assumption on the Schwinger--Dyson solution. Standard Poisson and conjugate Poisson boundary
limits give, almost everywhere,
\begin{equation}\label{eq:ch14}
 \mu_{\rm ac}(x)=|M(0+ix)|^2\nu(x),
\end{equation}
where we use measure symbols for densities where appropriate. Indeed $\Re
M(s+ix)\to\pi\mu_{\rm ac}(x)$, $\Re\Sigma(s+ix)\to\pi\nu(x)$. Both Cauchy transforms of finite
positive measures have finite boundary values almost everywhere (alternatively use the bounded
analytic Cayley transforms and Fatou's theorem, excluding a constant boundary value on a
positive-measure set by uniqueness). Equation \eqref{eq:ch12} makes the boundary value of $M$
nonzero almost everywhere. Taking real parts in the reciprocal gives \eqref{eq:ch14}.

Since $\nu$ is nonzero and absolutely continuous, $\eta$ has a nonzero absolutely continuous
part. It dominates a nonzero bounded, even, compactly supported density. Its $(q-1)$-fold
convolution is continuous and positive on some open interval $I$, so $\nu$ is bounded below on
compact subintervals of $I$. On each such subinterval $\Re\Sigma(s+ix)$ is bounded away from
zero for small $s$, hence $|M(s+ix)|$ is bounded by \eqref{eq:ch12}. This rules out any
singular part of $\mu$ there and bounds its density there (pass to the weak Poisson boundary
limit). Moreover the density is positive almost everywhere there by \eqref{eq:ch14}. Repeat
using $I$ and $-I$ by taking the even density of $\eta$ on their union truncated above by one,
restricting to bounded intervals. Its $(q-1)$-fold convolution is strictly positive in the
interval centered at the center of $I$ of radius $(q-1)$ times that of $I$, using $q/2$ copies
of $I$ and $q/2-1$ copies of $-I$. Positivity follows by integrating over the open set of
decompositions of an interior point, with densities positive almost everywhere. Starting with
a bounded subinterval and iterating covers the whole line.

Thus $\mu,\eta$ have densities positive almost everywhere, locally bounded, and $\omega$ has
density positive almost everywhere. In density notation \eqref{eq:ch14} yields
\begin{equation}\label{eq:ch15}
 \eta(x)=|M(0+ix)|^2 \zeta(x)\quad\text{a.e.},\qquad
 \omega*\eta\ge(q-1)\zeta .
\end{equation}

\section{The growth rate is a simple positive pole}\label{sec:ch4}

The eigenvalue criterion of \cite{GK,ZGK} appears here by transforming
the two real times in \eqref{eq:ch7}. We work with the transform of the
whole series. This will justify the asymptotic form and the sign of its
coefficient. For complex $z$ with $\Re z>0$ and real $x$ put
\[
 R_z(x)=M(z+ix)M(z-ix).
\]
Let $B$ be
convolution with $\omega$ on $L^2(\mathbb R,dx)$. It is bounded and positive semidefinite,
since its Fourier multiplier is $w(t)\ge0$. Its kernel is positive almost everywhere. For real
$s>0$ put
\[
 g_s(x)=|M(s+ix)|,\qquad S_s=g_s B g_s,\qquad
 \kappa(s)=\|S_s\|.
\]
Functions in operator products act by multiplication. We have $g_s>0$, $g_s\in L^\infty\cap
L^2$. Indeed, uniformly over compact subintervals of $s>0$,
$|M(s+ix)|\le C/(1+|x|)$ by splitting the measure at $|x|/2$ and using its second moment.
Therefore $S_s$ is Hilbert--Schmidt since $\omega$ has $L^2$ density. Its top eigenvalue is
positive and simple with a positive eigenfunction because taking absolute values in the quadratic
form strictly improves any real sign-changing top vector, and the kernel is strictly positive
almost everywhere. The eigenvalue is analytic in $s>0$ since it is also the simple top eigenvalue
of $R_s B$, which extends as a holomorphic Hilbert--Schmidt family $T_z=R_z B$. The nonzero
eigenvalues and algebraic multiplicities agree by interchanging the factors $g_s$ and $g_s B$.

\subsection{Existence and uniqueness of a crossing}\label{sec:ch4.1}

For real $s>0$ let $D_n(s)=\int_0^\infty e^{-2st} F_n(t,t)\,dt$. Then
\begin{equation}\label{eq:ch16}
 D_n(s)=\frac1{2\pi}(g_s,S_s^n g_s).
\end{equation}
In fact the double Laplace--Fourier integral of $F_n(t,u)$ with factor $e^{-s(t+u)-ix(t-u)}$
is $R_s(x)$ for $n=0$ and is obtained by applying $T_s$ at each step of \eqref{eq:ch7}. This
is just Fubini and the Fourier representation of $w$ (the measure is even). The results are in
$L^1$ since $R_s$ is and convolution is bounded there. Integrating in $x$ and dividing by
$2\pi$ recovers the diagonal by Fourier inversion in $t-u$, the integrated section being
continuous. This proves \eqref{eq:ch16}.

As $F_n(t,t)\ge0$, the functions $D_n(s)$ are log convex. The positive projection on the top
eigenspace gives $D_n(s)^{1/n}\to\kappa(s)$. Thus $\log\kappa$ is convex. Also
$\kappa(s)\le\|B\|/s^2\to0$ at infinity. It follows that $\kappa'(s)<0$ everywhere, since a nonnegative logarithmic derivative at even one point would forbid decay.

For the other end, $\liminf_{s\downarrow0}\kappa(s)\ge q-1$. To see this, take
\[
 f_L(x)=\mathbf{1}_{[-L,L]}(x)\,\eta(x)/|M(0+ix)| .
\]
It is a nonzero $L^2$ function by \eqref{eq:ch15} and local boundedness of $\eta$, with
squared norm $\int_{-L}^L\eta\zeta$. Fatou in its positive Rayleigh numerator gives
\[
 \liminf_{s\downarrow0}\kappa(s)
 \ \ge\
 \frac{\int_{[-L,L]^2}\eta(x)\omega(x-y)\eta(y)\,dx\,dy}
 {\int_{-L}^L\eta\zeta}.
\]
Fatou's lemma applied to \eqref{eq:ch13} and the Poisson boundary values give a finite full denominator. Its positivity follows from \eqref{eq:ch15}. Let $L\to\infty$ and apply \eqref{eq:ch15}. Thus there is exactly one
$s_*>0$ with $\kappa(s_*)=1$.

\subsection{Dominant pole and inversion}\label{sec:ch4.2}

For real $s>s_*$, summing \eqref{eq:ch16} for $n\ge1$ gives
\begin{equation}\label{eq:ch17}
 D(s):=\int_0^\infty e^{-2st}C_\beta(t,t)\,dt
 =\frac1{2\pi}\int_{\mathbb R}
 R_s(x)\,[B(I-T_s)^{-1}R_s](x)\,dx
 =\frac1{2\pi}(g_s,S_s(I-S_s)^{-1}g_s).
\end{equation}
Positivity justifies the sum, including the fact that it diverges at $s=s_*$. The middle
formula gives a meromorphic continuation to $\Re z>0$ by analytic Fredholm theory, with no
conjugation in the integral. At $s_*$ there is a simple pole with positive residue by
simplicity, positive projection and $\kappa'(s_*)<0$.

We exclude all other poles on or to the right of this line. If $z=s+iv$ and $T_z f=f$,
$f\ne0$, put $h=|f|/\sqrt{|R_z|}$. This belongs to $L^2$ since $h=\sqrt{|R_z|}\,|B f|$, and
\[
 \|h\|^2\le (h,\sqrt{|R_z|}\,B\sqrt{|R_z|}\,h).
\]
Now $\sqrt{|R_z(x)|}=\sqrt{g_s(x+v)g_s(x-v)}$. Cauchy--Schwarz in the kernel integral bounds
the last expression by the geometric mean of the quadratic forms for the two translated $S_s$
at $h$, hence by $\kappa(s)\|h\|^2$. If $s=s_*$ equality forces $h$ to be a top eigenfunction
of both translates. For $v\ne0$ this is impossible, since two translates of the same
normalized positive eigenfunction would coincide, making a nonzero $L^2$ function periodic.
This proves the exclusion.

On each fixed positive compact range of real parts, $\|R_{s+iv}\|_2=O((1+|v|)^{-1})$ by the
above decay of $M$ applied to $x+v$ and $x-v$. Hence the Hilbert--Schmidt norm of $T_{s+iv}$
tends to zero and the middle integral in \eqref{eq:ch17} is $O((1+|v|)^{-2})$ for large $|v|$.
By discreteness of poles there is a strip extending to $s_*-\epsilon>0$ with no others,
between that line and any fixed inversion line to the right. Inverting \eqref{eq:ch17} and
shifting to $s_*-\epsilon$ gives
\[
 C_\beta(t,t)=2\operatorname{Res}_{z=s_*}D(z)\,e^{2s_* t}
 +O(e^{2(s_*-\epsilon)t}).
\]
Indeed, \eqref{eq:ch17} gives integrability of the continuous diagonal
with the exponential weight on the right line. The transform is integrable in imaginary part by the decay just proved. This
justifies Fourier inversion and the contour shift, with factor two from the Laplace
convention. To give the coefficient explicitly, let $u_*$ be the
positive unit eigenfunction of $S_{s_*}$ for the eigenvalue one.
Taking the real limit of $(s-s_*)D(s)$ in \eqref{eq:ch17} gives
\[
 \lambda_\beta=2s_*,\qquad
 A_\beta=\frac{|(g_{s_*},u_*)|^2}{-\pi\kappa'(s_*)}>0.
\]
Here the complementary spectral subspace contributes a bounded term
by the gap at one and norm continuity. This derivative formula is the
analogue for \eqref{eq:obs} of the prefactor relation in \cite{GK}.
If $s_*\ge\pi/\beta$, the positive leading term contradicts the
integrability in \eqref{eq:ch11}. Hence $s_*<\pi/\beta$.

\section{Testing the transfer operator with the conformal mode}\label{sec:ch5}

Recall that $a=2/q\in(0,1)$ and that $b$ from \eqref{eq:ir3} satisfies
$c_q b^q C_a C_{2-a}=1$ where $C_p=2\Gamma(1-p)\cos(\pi p/2)$.
We restore subscripts $\beta$ on the spectral objects where needed. Rescale
\[
 \widetilde\mu_\beta(E)=\beta^a\mu_\beta(E/\beta),\quad
 \widetilde\eta_\beta(E)=\beta^a\eta_\beta(E/\beta),\quad
 \widetilde\omega_\beta(E)=\beta^{2-2a}\omega_\beta(E/\beta)
\]
for Borel sets $E$. Define $\widetilde M_\beta(z)=\beta^{a-1}M_\beta(z/\beta)$.

\subsection{Convergence of the thermal transforms}\label{sec:ch5.1}

First,
\begin{equation}\label{eq:ch18}
 \widetilde\mu_\beta([-L,L])\le C(1+L)^a\qquad(\beta\ge1,\ L>0).
\end{equation}
Indeed for $v>0$, setting $p_v=\mu_\beta([-v,v])$, one has
$M_\beta(v)\ge p_v/(2v)$ and $\Sigma_\beta(v)\ge C p_v^{q-1}/v$. For the second inequality use
the positive Lehmann product, under which the measure of $[-(q-1)v,(q-1)v]$ for the $q$ contribution to
$\nu$ is at least $c_q2^{2-q}p_v^{q-1}$. This follows by sampling independent absolute
energies at most $v$ and then their thermally biased signs as in Section~\ref{sec:ir2.1}, or
by expanding the hyperbolic cosines with all signs. Equation \eqref{eq:ch12} yields
\eqref{eq:ch18}.

By \eqref{eq:ir3} the Fourier transforms of $\widetilde\eta_\beta$ converge pointwise to
\[
 l_c(t)=b\pi^a(\cosh\pi t)^{-a}.
\]
Thus these measures converge weakly to its representing positive finite measure, denoted by
$\eta_c$. Since $\widetilde\mu_\beta=2\cosh(x/2)\widetilde\eta_\beta$, there is local weak
convergence of $\widetilde\mu_\beta$ as well. By evenness, the kernel for $\widetilde
M_\beta(z)$ can be taken to be $z/(z^2+x^2)$. Equation \eqref{eq:ch18} controls its tails uniformly on
compact subsets of $\Re z>0$. We get locally uniform convergence to a holomorphic $M_c(z)$.
Moreover
\[
 \widetilde\omega_\beta \ \Rightarrow\ \omega_c,\qquad
 \widehat\omega_c(t)=(q-1)c_q l_c(t)^{q-2}.
\]
Indeed the terms of order $p>q$ have the extra factor $\beta^{-a(p-q)}$.

The limit of the retarded transform is
\begin{equation}\label{eq:ch19}
 M_c(z)= b C_a(2\pi)^{a-1}
 \frac{\Gamma(z/(2\pi)+a/2)}{\Gamma(z/(2\pi)+1-a/2)} .
\end{equation}
For at $x_k=(2k+1)\pi$, the rescaled $M$ equals the sine coefficient of $\beta^aG_\beta(u)$ on
the unit interval. Equation \eqref{eq:ch18} and the Lehmann integral bound this function by
$C\min(u,1-u)^{-a}$, so \eqref{eq:ir3} and the sine integral \eqref{eq:ir21} give
\eqref{eq:ch19} at these frequencies. To extend it, on each half-plane $\Re z\ge\epsilon>0$
the gamma ratio is bounded by its beta integral, and the limiting Stieltjes integral has at
most polynomial growth (split at $2|z|+1$, using \eqref{eq:ch18} and the $1/\epsilon$ kernel
bound on the inner part). Divide the difference by a sufficiently large power of $1+z$ and
apply the same Blaschke argument as in \eqref{eq:ch12}. This step avoids assuming pointwise
convergence on the real-time boundary of a thermal strip.

\subsection{A sharp lower bound}\label{sec:ch5.2}

For any $\sigma>0$, dilating the frequency in $S_{\sigma/\beta}$ by $x\mapsto x/\beta$ gives
the unitarily equivalent operator
\[
 |\widetilde M_\beta(\sigma+i\,\cdot\,)|\,
 B_{\widetilde\omega_\beta}\,
 |\widetilde M_\beta(\sigma+i\,\cdot\,)| ,
\]
where $B_\alpha$ denotes convolution with the measure $\alpha$. The scaling factors cancel. On
every compactly supported continuous test vector its quadratic form converges to that with
$M_c,\omega_c$ by local uniform convergence and weak convergence. Consequently
\begin{equation}\label{eq:ch20}
 \liminf_{\beta\to\infty}\kappa_\beta(\sigma/\beta)
 \ge\big\| g B_{\omega_c} g\big\|,\qquad
 g(x)=|M_c(\sigma+ix)| .
\end{equation}
These are positive semidefinite bounded operators.

We include the conformal eigenvalue calculation to fix the normalization. For $p>0$ write
\[
 f_p(x)=\int_{\mathbb R}e^{-ixt}(\cosh\pi t)^{-p}\,dt
 =\frac{2^{p-1}}{\pi\Gamma(p)}
 \left|\Gamma\big(p/2+ix/(2\pi)\big)\right|^2,
\]
by substitution $e^{2\pi t}$ in the beta integral. Take $p=a+\sigma/\pi$. Then
$B_{\omega_c}f_p=(q-1)c_q b^{q-2}\pi^{2-2a} f_{p+2-2a}$. From \eqref{eq:ch19},
\[
 g^2 B_{\omega_c} f_p
 = (q-1)c_q b^q C_a^2
 \frac{\Gamma(p)}{\Gamma(p+2-2a)} f_p
 = \frac{\Gamma(3-a)\Gamma(a+\sigma/\pi)}
 {\Gamma(1+a)\Gamma(2-a+\sigma/\pi)} f_p .
\]
In the last equality use the equation for $b$ and gamma recurrence. The vector $f_p/g$ is
nonzero in $L^2$ by Stirling, so this is an eigenvalue of the symmetric operator in
\eqref{eq:ch20}. It equals one at $\sigma=\pi$ and is strictly greater than one at every
$0<\sigma<\pi$, since $\Gamma(p)/\Gamma(p+2-2a)$ decreases strictly. Hence for all
sufficiently large $\beta$, the decreasing transfer norm crosses one at $s_*>\sigma/\beta$.
Combined with the already proved strict $s_*<\pi/\beta$, this gives
$\beta\lambda_\beta=2\beta s_*\to2\pi$.
This proves Theorem~\ref{th:chaos}. \hfill$\Box$

\part{Macroscopic thermalization}
\section{The quartic model and dephasing}\label{sec:ma1}
We now prove Theorem~\ref{th:page}. Throughout Part III write
$a=a_A=2^m$, $b=b_B=2^{n-m}$, $d=ab$, $M=2m$ and
$\rho=\rho_{\rm in}$. We use $\gamma_i=\psi_i$ and write $\gamma_S$
for their ordered product on a set $S$. A constant change in time scale
preserves the infinite-time distribution. Absorbing the sign in the
Gaussian variables, we can therefore take
\[
 H=\sum_{i<j<k<l} G_{ijkl}\gamma_i\gamma_j\gamma_k\gamma_l,
 \qquad G_{ijkl}\ \text{independent real }\mathcal N(0,N^{-3})
 \quad(i<j<k<l).
\]
Extend $G$ by complete antisymmetry. The Gaussian is invariant under
orthogonal changes of Majorana coordinates, which act on it by the
fourth exterior power. These changes extend to unitary conjugations of
the full matrix algebra. Thus working in coordinates adapted to the
fixed cut leaves the law of $H$ unchanged.

\subsection{The dephasing problem}

Write $\tau=d^{-1}\Tr$, and use the Hilbert space of operators with inner product
$\tau(X^*Y)$. The $\gamma_S$ are an orthonormal basis. Let $P_k$ be the orthogonal projection
to grade $|S|=k$, $L=[H,\cdot]$ the self-adjoint Liouvillian, and
\[
 D=1_{\{0\}}(L),\qquad D X=\sum_\alpha E_\alpha X E_\alpha
\]
with projections $E_\alpha$ onto the distinct energies. Thus $\bar\rho=D\rho$. We first control the multiplicity of each energy. For each fixed
$k$, we then show that all but boundedly many singular values of
$DP_k$ tend to zero. The estimates in Lemma~\ref{lem:weights} turn
this statement into a summable bound over the entire subsystem algebra.

We prove the spectral nonresonance needed for the dynamics as well. It will give independent
phase moments of every fixed order. At the Page transition
we prove a random-matrix limit using those moments, the two dephased marginals and a purity
bound on the full dephased state.

\section{Exact energy resonances}\label{sec:ma2}

\begin{lemma}[Nonresonance]\label{lem:res} Almost surely for all sufficiently large sizes,
distinct energies have multiplicity one if $4\mid n$ and two otherwise. For each fixed $K$,
for sufficiently large $n$ almost surely there is no relation
\[
 \sum_\alpha m_\alpha h_\alpha=0,\qquad
 0<\sum_\alpha |m_\alpha|\le K,\quad m_\alpha\in\mathbb Z
\]
among the distinct energies $h_\alpha$.

\end{lemma}

\begin{proof} In Jordan--Wigner coordinates the odd generators are real, the even ones
imaginary. Complex conjugation composed with the product of the even generators for $n$ even,
or the odd generators for $n$ odd, gives an antiunitary $J$ fixing every $\gamma_i$. Its
square is $(-1)^{n(n-1)/2}$. It commutes with $H$ and reverses each
$Z_i=i\gamma_{2i-1}\gamma_{2i}$, hence anticommutes with parity $\prod_i Z_i$ when $n$ is odd.
Thus if $4\nmid n$, every level is at least double and indeed has even multiplicity, by parity
pairing or $J^2=-1$.

It suffices to construct a witness for each sufficiently large size, with the asserted
multiplicities and no listed relation. In the forced-double case the characteristic polynomial
is a square. The monic square root has polynomial coefficients in the couplings, by equating
coefficients successively from the top. Use this reduced polynomial in that case, and the
characteristic polynomial otherwise. The discriminant and the product of the finitely many
listed linear forms on its roots are symmetric polynomials in the roots. A witness makes them
nonzero, proving genericity for the full Gaussian law.

Start from the diagonal quartic
\[
 H_0=\sum_{i<j}u_{ij}Z_i Z_j,\qquad
 e_s=\sum_{i<j}u_{ij}s_i s_j,\quad s_i\in\{-1,1\}.
\]
For generic $u$, its clusters are exactly the pairs $[s]=\{s,-s\}$. As linear forms in $u$,
differences $e_s-e_t$ of distinct clusters are proportional only for the same unordered pair.
Indeed the nonzero coefficients, of modulus two, form a complete bipartite cut (where $s_i
t_i$ changes sign). Their signs determine $s$ up to overall sign when the difference is
oriented, by connectedness.

Perturb to $H_0+\epsilon V$, using only products of one Majorana from each of four distinct
complex modes. Such a term flips those four signs. For each four-set $F$ all 16 choices are
allowed, with independent real parameters. Its entire transition $s\to s^F$ has amplitude
\[
 \eta_F(s)\,w_F(s|_F),\qquad
 w_F(-v)=\overline{w_F(v)},\qquad |\eta_F(s)|=1 .
\]
Here $\eta_F$ is the amplitude for all odd generators and $w_F$ ranges over \emph{all} such
functions. In fact replacing an odd generator by its even partner amounts to appending
$-iZ_i$. Hence the functions are the Fourier characters $\prod_{i\in U}(-iv_i)$ with arbitrary
real coefficients. After complexification all $w_F(v)$ are independent variables. Products for
disjoint four-sets commute.

Denote by $P$ the two-dimensional projection at a cluster and $Q=1-P$. Near $e_s$ its
eigenvalues solve the two by two Schur complement equation for the matrix
\[
 e_sP+\epsilon^2 PVQ(z-Q(H_0+\epsilon V)Q)^{-1}QVP
\]
at $z$ (inverse on the range of $Q$), since $PVP=0$ for $n>4$. The diagonal entries are equal
for real $z$ by $J$. The common eigenvalue expansion through order two, for $n>8$, is
\begin{equation}\label{eq:ma1}
 e_s+\epsilon^2 f_s+O(\epsilon^3),\qquad
 f_s=\sum_{|F|=4}\frac{|w_F(s|_F)|^2}{e_s-e_{s^F}}.
\end{equation}
The off-diagonal cannot connect $s$ to $-s$ in two steps. For $4\nmid n$ each nearby cluster
is forced double.

Let $l_s$ be the sum of the relation coefficients in cluster $[s]$, counting the forced-double
level just once. If $\sum_{[s]} l_s f_s$ vanishes identically then $l_s=l_{s^F}$ by comparison of
residues on the linear hyperplane for that unordered pair, using the difference property above
and equality of the moduli of the reverse transitions. There is no other edge on that
hyperplane. Four-flips generate the even-flip group (take symmetric differences of two
four-sets meeting in three elements). Thus on the quotient by overall sign every connected
component has size at least $2^{n-2}$. For $K<2^{n-2}$, constancy implies $l_s=0$ throughout.
Consequently generic parameters dispose of every listed form except those with zero sum in
\emph{each} cluster. This finishes the forced-double case.

Suppose $4\mid n$, $r=n/4\ge3$. The first possible off-diagonal term, at order $r$, is a sum
over partitions $\mathcal P$ of the modes into four-sets and takes the form
\begin{equation}\label{eq:ma2}
 A_s=\sum_{\mathcal P} a_{s,\mathcal P}(u)\prod_{F\in\mathcal P}w_F(s|_F).
\end{equation}
This follows by expanding the resolvent at $e_s$, since in $r$ flips every mode has to flip exactly
once. The coefficient is the common product amplitude of the all-odd flips times the sum over
all orders of the blocks of the products of the $r-1$ intervening inverse energy differences.
All amplitudes agree by disjoint commutation. To see that every coefficient is nonzero as a rational function, choose
$u_{ij}=-s_i s_j$ so that $[s]$ alone is lowest and every denominator has the same sign. Hence
for generic real $u$ all coefficients are nonzero for all clusters. Evaluating at
$z=e_s+O(\epsilon^2)$ does not affect this leading term. For real $\epsilon\downarrow0$ the
two roots differ by
\[
 2\epsilon^r |A_s|+O(\epsilon^{r+1}).
\]
Indeed the common diagonal has derivative $O(\epsilon^2)$ in $z$, and the two equations are
common diagonal plus or minus the modulus of the off-diagonal equal to $z$. Each has a unique
nearby root by contraction.

For completeness, the numbers $|A_s|$ have \emph{no generic signed linear cancellation}. Fix
such a generic $u$. Each polynomial \eqref{eq:ma2} is irreducible over $\mathbb C$. Indeed, it is
multiaffine, so nonconstant factors would use disjoint sets of variables. Variables for
intersecting blocks cannot belong to different factors since they never co-occur in a
monomial, whereas monomials of factors with disjoint variables multiply without cancellation.
The intersection graph of four-sets is connected. Every variable in \eqref{eq:ma2} occurs, one
choice of $v$ per $F$. The conjugate polynomial on the real locus, complexified, has the
opposite choices $-s|_F$. Therefore all $A_s,\overline{A_s}$ (one representative per cluster)
are pairwise nonassociate by their variable sets. In the rational function field their
products $A_s\overline{A_s}$ are independent modulo squares by unique factorization. Their
square roots admit independent sign changes. Inductively the previously adjoined radicals give
the basis of square-free monomials in them, with distinct characters under sign changes. A
square root of a base-field element already in that extension would be a simultaneous
eigenvector and thus a base multiple of one such monomial, impossible for the next product.
This proves the assertion by induction. In particular a nontrivial linear combination of the
radicals is nonzero. Multiplying over all sign changes gives a nonzero polynomial. Its real
restriction cannot vanish identically, since the original real coefficients complexify to
independent variables by an invertible linear change.

Choose $u,V$ satisfying all the finitely many generic conditions (including nonvanishing of
the order-two tests when applicable, and of every $A_s$). The remaining putative relations
have opposite coefficients within each cluster, so their first nonzero test is exactly the one
on the splittings. Small enough positive $\epsilon$ gives the witness, proving the
lemma.\end{proof}

In particular, any polynomial in the phases $e^{-ith_\alpha}$ and their conjugates of fixed
total degree, for large enough $n$, has the same time mean as with independent uniform circle
phases. This statement keeps a \emph{single} phase on an entire doublet.

\section{Uniform estimates on a fixed grade}\label{sec:ma3}

\begin{proposition}[Dephasing on a fixed grade]\label{prop:grade} For each fixed $k$, there is
a deterministic $r_k<\infty$, not depending on $N$, such that
\[
 s_{r_k+1}(DP_k)\longrightarrow0
\]
in probability, where singular values are in nonincreasing order. Zero is used beyond the
available dimension.\end{proposition}

The exceptional rank allows for exact conservation laws. For instance $H$ itself is conserved in grade
four. Sections~\ref{sec:ma3}--\ref{sec:ma5} prove this proposition.

Let $E=\mathbb C^N$ with its standard basis, and define
\[
 T:E\to E^{\otimes3},\quad T_{abc,i}=G_{abci},\qquad
 \omega=N^{-1/2}\sum_i e_i\otimes e_i .
\]
We call each tensor position a wire. A split applies $T$ to one wire and a cup inserts $\omega$ on two new wires. Write $G_{2,2}$ for the flattening with two indices on each side. In operator
norm, in probability,
\begin{equation}\label{eq:ma3}
 \|T^*T-I\|=o(1),\qquad \|G_{2,2}\|=O(N^{-1/2}).
\end{equation}
For a real unit vector $v$, $\|Tv\|^2$ has law $6N^{-3}\chi^2_{\binom{N-1}3}$ by orthogonal
invariance. For real unit vectors on the two-index spaces each scalar coefficient of $G_{2,2}$
between them has variance at most $24N^{-3}$ by Cauchy--Schwarz over the 24 reorderings. The
usual $1/4$-nets of sizes at most $9^N$ and $9^{N^2}$ and the Gaussian and chi-square tails
prove \eqref{eq:ma3}. Real norms suffice for real matrices.

One other flattening is critical. Set
\[
 R_{cj,de}=\sum_{u,v}G_{uvcd}G_{uvej}.
\]
Then
\begin{equation}\label{eq:ma4}
 \|R+|\omega\rangle\langle\omega|\|=o(1).
\end{equation}
Indeed its expectation has entries
$(N-2)(N-3)N^{-3}(\delta_{ce}\delta_{dj}-\delta_{cj}\delta_{de})$,
a small swap minus an asymptotically unit radial projection. To bound fluctuations partition
the indices into $U,V$ and restrict the four external indices to $U$ and the two internal
indices to $V$. For unordered pairs $u,v$ in $V$ the matrices $(G_{uvcd})_{c,d\in U}$ are
independent Gaussian skew matrices. Each has eighth moment of its operator norm at most $C
N^{-8}$ by the same net argument with dimension at most $N$ (integrate the tail). The
restricted centered $R$ is thus a sum of independent centered matrices $Z_{uv}$, each a
centered tensor product up to transposition, permutations and factor two, with
$\E\|Z_{uv}\|^4\le C N^{-8}$. For $Z$ their sum,
\[
 \E\|Z\|^4\le\E\Tr(ZZ^*)^2
 \le C N^2 N^4 N^{-8}=O(N^{-2}).
\]
A singleton index-pair gives zero by independence. The other terms use at most two distinct
pairs, and Hölder bounds the products of norms.

Now average these restrictions over independent fair colors for membership in $U,V$. A nonzero
summand necessarily has $u,v$ distinct and outside all four external indices. Thus the
resulting centered matrix is $R-\E R$ entrywise multiplied by $2^{-2-l}$ where $l$ is the
number of distinct external indices. Undoing this costs a constant in operator norm, since the
reciprocal multiplier is a finite linear combination of products of equality tests among the
four positions, by partition into equality patterns. A same-side test restricts rows or
columns. A cross test is $\sum_i P_i X Q_i$ with orthogonal coordinate partitions on each
side, also contractive. This proves \eqref{eq:ma4}, even with convergence of the centered norm
in mean.

\subsection{Ordered diagrams}

All estimates in the rest of the proof of Proposition~\ref{prop:grade} are for fixed finite
numbers of tensor positions, on events where \eqref{eq:ma3}--\eqref{eq:ma4} hold with
deterministic errors tending to zero. Set $V_p\subset E^{\otimes p}$ to be the joint kernel of
$\omega^*$ on every pair and $T^*$ on every triple, with other positions left untouched.
$V_0=\mathbb C$. It is invariant under permutations of the input positions.

We build each diagram from $V_p$ into $E^{\otimes k}$ in three steps.

\begin{enumerate}
\item Start with the $p$ incoming positions of $\xi\in V_p$. On each put a rooted ternary tree by
repeated splits (including no splits).
\item Allow additional components coming from one cup each, followed on either side by any number of
splits.
\item Label the $k$ output leaves by their tensor positions.

\end{enumerate}

A component of type 2 in this construction is an \emph{unrooted} tree with internal vertices of degree four, or a
bare edge with two external leaves. The edge on which the cup was inserted can be chosen
arbitrarily. As a contraction the component is the product of copies of $G$ at the
vertices, summed over internal edge indices, with the one factor $N^{-1/2}$. A change of edge
only affects the sign through changes of local order of indices. We call such components
closed, even though their output leaves remain. Likewise permuting the children at an open
vertex changes just the sign. The underlying leaf-labeled diagram ignores these choices and
the numbering of the incoming positions, keeping track of an incoming permutation when it acts
on $\xi$.

\begin{lemma}[Ordered diagrams]\label{lem:diagram} For each fixed $k$ these images span
$E^{\otimes k}$ exactly. The maps are asymptotic isometries. Between two different underlying
leaf-labeled diagrams the cross Gram operator is $o(1)$ in operator norm. For identical
diagrams it is a signed permutation of input positions plus $o(1)$.

\end{lemma}

\begin{proof} To prove spanning by induction, observe that $V_k^\perp$ is the sum of the ranges of the
adjoints of its defining contractions. Those are just insertions of cups or splits applied to
tensor spaces of order $k-2$. Isometry follows by composition from \eqref{eq:ma3}. Identical
diagrams give the same maps up to the stated conventions, so it remains to prove the cross
estimate.

Call three output leaves meeting a common split a cherry. On a closed tree it suffices that
they meet a common vertex, since the cup can be recut on the remaining incident edge. For example, a closed component with a single vertex and output
labels $a,b,c,d$ has tensor $N^{-1/2}G_{abcd}$ up to sign. Any
three labels form a cherry. Contracting the first three with $T^*$
gives, up to sign,
\[
 \frac1{\sqrt N}\sum_{a,b,c}G_{abci}G_{abcd}
 =\frac1{\sqrt N}(T^*T)_{id}.
\]
The resulting two-wire vector differs from $\omega$ in norm by at
most $\|T^*T-I\|$. This example explains why changing the cup edge
must be allowed when matching two diagrams.

For a general contraction we need an error uniform in the incoming
tensor. We first handle a cap, then a triple contraction.

\begin{itemize}
\item A cap $\omega^*$ on two exposed leaves is $o(1)$ unless it removes a bare cup. Two primitive
positions are killed by definition. Two children of one split are killed by antisymmetry. A
single bare cup endpoint contracted with another position gives a wire identification times
$1/N$. If at least one selected leaf comes from a split, take a last such parent, leaving the
other selected position already exposed. With one child selected the contraction on the parent
input and that other position is a balanced flattening of $G$ times $N^{-1/2}$, of small norm.
In these operations one may put the cup of a nontrivial closed component on an internal edge,
or, at a single vertex, on an unselected leaf edge.
\item Apply $T^*$ to three selected outputs. If two endpoints of a bare cup were selected this is
zero. One endpoint gives a balanced flattening times $N^{-1/2}$ on the other two positions. If
all three are primitive this is zero. Otherwise choose the cup edges as above (at a lone
vertex at least one leaf is unselected). Among the parents of selected leaves choose a last
one in the ancestor order. Split operations on its unselected descendants can be factored out
after the contraction. The other selected positions not belonging to this split can all be
exposed before it, since none is below it. Thus the part prior to this split is itself a
diagram, with the input to this split exposed as a leaf. All factored-out operations have
bounded norm.
\item If just one of its three children is selected, the contraction of $T$ with $T^*$ uses one
common index. First use a balanced flattening from the other two selected positions to the
output of $T^*$ and this common index. Then use another from the common index and the parent input
to the two remaining children. The operator norm is at most $\|G_{2,2}\|^2$. For two selected
children the map is \eqref{eq:ma4} up to signs and ordering. Its only potentially large term
applies a cap to the parent input and the third selected leaf of the earlier diagram. By the
cap argument this is negligible unless those are partners of the same bare cup there. In that
case the parent vertex in the original closed component meets all three selected leaves, a
cherry after recutting. For three selected children it is already a cherry. A matching cherry
can always be removed with error $o(1)$ by $T^*T=I+o(1)$ in an appropriate orientation.

\end{itemize}

To compute a cross Gram, peel a bare cup or cherry of the first diagram by applying the
corresponding contraction to the second. Every nonempty collection of vertices has such a
cherry (an end vertex of the internal tree suffices for a closed component). A mismatch gives
the small operator just proved. A match reduces the number of leaves by two, with a new
labeled leaf in place of a cherry. Matching reduced diagrams would imply matching originals by
reinsertion. If one diagram consists solely of primitive positions, peel from the other. If
both do, the answer is the input permutation. This proves the lemma.\end{proof}

\section{Alternation and the limiting generator}\label{sec:ma4}

Use $\operatorname{Alt}_k$ for the orthogonal alternating projection. Identify grade $k$ with
its range by sending $\gamma_{i_1}\cdots\gamma_{i_k}$ for increasing indices to
$\sqrt{k!}\operatorname{Alt}_k(e_{i_1}\otimes\cdots\otimes e_{i_k})$. Denote the map
$\sqrt{k!}\operatorname{Alt}_k$ by $W_k$, with values in exterior space. Thus $W_k$ on a
simple tensor is ordinary wedge multiplication, without extra factors.

We use three spaces to record the shapes of the alternating tensors.

\begin{itemize}
\item $\mathcal T$ has as orthogonal basis the unordered rooted ternary trees (including a single
leaf $o$), with squared norm the order of the rooted automorphism group.
\item $\mathcal C$ has as orthogonal basis the unordered closed forests, including the empty forest.
Choose a representative and local index orders for each shape. For an automorphism take the
sign of the leaf permutation times the product of the signs of the changes of order of the
four incident edges at the vertices. Retain only shapes on which this character is trivial. Their squared norms are the orders of their automorphism groups (including permutations of
identical components). A discarded shape gives zero exactly after alternation, by applying the
offending automorphism. This discards a bare cup, for example. The definition of the character
is independent of the local orders since initial and final changes cancel.
\item On $V_p\otimes\mathcal T^{\otimes p}$ use the alternating projection $A_p$ for the
\emph{simultaneous} permutations on the two sets of $p$ positions. Define the model space
\[
 \mathcal F_N=\bigoplus_{p\ge0} A_p(V_p\otimes\mathcal T^{\otimes p})\otimes\mathcal C .
\]
\end{itemize}

Grade means total number of leaves. Empty tensors have grade zero. Each grade uses only
finitely many shapes, independently of $N$.

For rooted trees use any planar order, taking child indices in that order before the parent
index at each vertex, and leaves in recursive order. Such a choice has no effect after
alternation since all three child trees have odd leaf count, so a child swap cancels the skew sign
of $G$. For a list of open trees $t=(t_1,\ldots,t_p)$ and closed forest $C$, let $U_{t,C}$ be
the corresponding ordered tensor diagram, with the open leaves first. On each grade define
\begin{equation}\label{eq:ma5}
 F_N:\ \sqrt{p!}\, A_p(\xi\otimes t_1\otimes\cdots\otimes t_p)\otimes C
 \longmapsto W_k U_{t,C}\xi .
\end{equation}
Swapping open components produces the alternating sign and permutes the
input positions, so the map is well-defined. At fixed grade it is onto by Lemma~\ref{lem:diagram} and
\begin{equation}\label{eq:ma6}
 \|F_N^*F_N-I\|=o(1).
\end{equation}
In fact $W_k^*W_k$ is the signed sum of the $k!$ permutations. In a Gram entry only matching
leaf-labeled diagrams survive up to $o(1)$ in operator norm. They must have the same closed
shape and be related by a matching permutation of the open list. For each such permutation the
number of matches is
$|\operatorname{Aut} C|\prod_i|\operatorname{Aut}t_i|$. Their signs after the vertex factors are just the sign of the open permutation, with that
permutation acting on the input tensor. This is precisely the inner product on the left of
\eqref{eq:ma5}, since $p!A_p$ is the signed permutation sum. There are only boundedly many
lists at fixed grade. The operator estimates for the spanning lists therefore give
\eqref{eq:ma6} on the projected space. To see this, expand any already alternating tensor in the
orthogonal list basis and apply $A_p$ back to that expansion. In particular $F_N$ is
invertible grade by grade for large $N$ on the stated good events. Only finitely many grades
at a time will be used.

\subsection{Growth and pruning}

Define a raising operator $R_+$ on $\mathcal T$ by summing over all choices of a leaf at which
to insert one split, with coefficient $1/3$ each. Define $C_+$ on $\mathcal C$ in the same
way, dropping discarded outputs, keeping the sign from returning to the chosen vertex orders
and leaf order after alternation. More explicitly, replace the chosen leaf by three successive
leaves with the new vertex ordered children first, input last. Compare with the representative
of the output by any isomorphism, using the product of local signs and the leaf sign. For
retained shapes the result is independent of the isomorphism. Reorienting a representative
merely changes its basis sign. Put
\[
 R_0=R_++R_+^*,\qquad C_0=C_++C_+^*,\qquad
 L_*=\sum_{i=1}^p R_0^{(i)}+C_0
\]
on sector $p$, acting trivially on $V_p$. The sum commutes with simultaneous permutations.

The actual $L$ connects only grades differing by two because in the monomial commutator the overlap
with a quartic term must be odd. Its raising part $L_+$ is the exterior derivation replacing
each input $e_i$ by
\[
 2\sum_{a<b<c} G_{abci}\, e_a\wedge e_b\wedge e_c
 =\tfrac13 W_3 T e_i .
\]
This follows from the commutator on a single Majorana and the ordinary Leibniz rule. In top
grade the products become exterior products. In particular applying this rule to a wedge of
possibly repeated indices is still correct, since it is a degree-two derivation. Consequently
\[
 L_+F_N=F_N L_{*,+}
\]
exactly, where $L_{*,+}$ is the raising part just defined. There is no factor depending on the
grade in this identity because of $W_k$. Taking adjoints with \eqref{eq:ma6} gives, for each
fixed finite range of grades,
\begin{equation}\label{eq:ma7}
 L F_N=F_N L_*+o(1)
\end{equation}
in operator norm there, including all the outgoing blocks. Indeed the inverse and adjoint of
each grade map differ by $o(1)$ and the model blocks have bounded norms at fixed grade. The
norms of the actual blocks are then bounded there too. One may iterate \eqref{eq:ma7} for any
fixed polynomial, using finitely many more grades.

\subsection{Domains and growth bounds}

We record a linear bound to control moment problems. For either tree or forest growth,
consider shapes $U,V$ of $k,k+2$ leaves. Let $g$ count leaves of $U$ giving $V$ and $h$ count
ways to designate a terminal cherry of $V$ giving $U$ on pruning. For closed trees this
includes specifying the three terminal edges at the vertex. Marking a leaf before growth is
equivalent, up to isomorphism, to marking the corresponding cherry afterwards. The stabilizer
after growth has order six times that beforehand, from permuting the three new leaves. Summing
the orbit sizes gives
\[
 \frac{|\operatorname{Aut}V|}{|\operatorname{Aut}U|}
 =\frac{6h}{g}\quad(g>0).
\]
Thus each normalized matrix entry has modulus at most $\sqrt{6gh}/3$, even if some signs
cancel. For a given $U$ the sum of its $g$ counts is at most $k$, and for a given $V$ the sum
of its $h$ counts is at most $4(k+2)$ by counting terminal vertices. Cauchy--Schwarz on pairs
$(U,V)$ gives raising-block norm $O(k+1)$. This estimate holds also for the adjoint blocks.
Hence on finitely supported vectors of initial grade at most $k$, powers of the symmetric
operators, including the finite tensor sums for fixed $p$, are bounded in norm by
\[
 \|\xi\|\prod_{j=0}^{l-1} C_p(k+2j+2)\quad\text{at power }l.
\]
They are essentially self-adjoint on these domains by the analytic vector theorem, and
spectral measures of these vectors have a finite exponential moment about zero (also immediate
by summing even moments). We use the self-adjoint closures. In particular the tensor sums
agree with the operators from the joint spectral calculus on the factors, by uniqueness of the
self-adjoint extension, and permutation projections reduce them.

\section{Absence of point spectrum in the open sectors}\label{sec:ma5}

The vacuum spectral measure $\mu$ of $R_0$ at the root leaf $o$ is symmetric, by multiplying
each tree by $(-1)^{\#\text{ internal vertices}}$. Decompose
\[
 \mathcal T=\mathbb C o\ \oplus\ \operatorname{Sym}^3\mathcal T .
\]
A nontrivial tree with child trees $t_1,t_2,t_3$ corresponds to $\sqrt{6}$ times the
orthogonal symmetrization of $t_1\otimes t_2\otimes t_3$. This is unitary by the automorphism
norms, including repeated children. In this decomposition $R_0$ has top entry zero, lower
block $\sum_{i=1}^3 R_0^{(i)}$ restricted to the symmetric cube, and connecting vector
$(\sqrt6/3)o^{\otimes3}$. Indeed all growth below the root acts on the children. Its reverse
connects to the vacuum only for the single cherry. The operator identity follows first on
finite trees and then by the domain observation above. Schur complementation for $\Re z>0$
yields
\begin{equation}\label{eq:ma8}
 \int\frac{d\mu(x)}{z+ix}
 =\left(z+\frac23\int\frac{d\mu^{*3}(x)}{z+ix}\right)^{-1}.
\end{equation}
If $\mu$ has an atom at $y$, so does $\mu^{*3}$ at $y$ by the triple $y,y,-y$. At
$z=\epsilon-iy$ the real part on the left is at least the mass divided by $\epsilon$. The
modulus on the right tends to zero by the same lower bound for the real part in its
denominator. This is impossible.

We next exclude eigenvectors orthogonal to the vacuum. Let $\mathcal P$ denote
the closed span of the eigenvectors of $R_0$. Since the spectral measure at $o$ has no atoms, $\mathcal P$ is orthogonal to $o$. An eigenvector is therefore in
the symmetric cube and is an eigenvector of the tensor sum there. For a tensor sum the pure
point space is contained in the tensor product of the pure point spaces since on simple tensors
with one continuous factor the convolution has no atoms, and those tensors span the orthogonal
complement. Thus $\mathcal P$ lies in the symmetric cube of $\mathcal P$ in the above
decomposition. By induction it is orthogonal to every tree of bounded height, hence zero.
Consequently the model operator in any sector $p\ge1$ has no atoms, even with the closed
factor present.

To conclude Proposition~\ref{prop:grade}, fix $k$. There are finitely many shape vectors at
grade $k$ in the \emph{unprojected} spaces $\mathcal T^{\otimes p}\otimes\mathcal C$ for $1\le
p\le k$. Take the sum $\nu$ of the spectral measures of normalized orthogonal list vectors
there under the corresponding tensor sums. This measure is independent of $N$ and atom-free with an
exponential moment. Since polynomials are dense in $L^2(\nu+\delta_0)$,
we can approximate the indicator of zero and normalize at zero. For
each $\epsilon>0$ this gives a real polynomial $Q$ with $Q(0)=1$ and
$\int |Q|^2d\nu<\epsilon^2$. For density, a function orthogonal to every polynomial gives
by multiplication a finite measure whose Fourier transform is analytic in a strip and vanishes
to all orders at zero. Uniqueness gives zero. The sum of squares defining this bound controls
the operator norm of $Q(L_*)$ from the grade-$k$ open shapes, also after tensoring with the
varying primitive spaces and restricting to the simultaneous alternating projection.

For $x$ in that open grade subspace, \eqref{eq:ma7} and $D Q(L)=D$ give
\[
 \|D F_N x\|\le \|Q(L) F_N x\|\le(\epsilon+o(1))\|x\|.
\]
Its image in grade $k$ has codimension at most the number $r_k$ of closed shapes of grade $k$
with no open roots, by \eqref{eq:ma5}--\eqref{eq:ma6}. The min-max characterization of
singular values and arbitrariness of $\epsilon$ prove the proposition. For $k=0$ take $r_0=1$.
\hfill$\Box$

\section{From bounded grades to a macroscopic matrix algebra}\label{sec:ma6}

We now convert Proposition~\ref{prop:grade} into a bound for the full
matrix algebra of a fixed cut. The central point is that the input and
output Majorana words can have a highly nonuniform overlap. We will
sample conditionally on this overlap. Recall $U(j,L)$ and $U_j$ from
Lemma~\ref{lem:weights}. Put $\ell_j=\min(j,N-j)$. Stirling's bounds
and the binomial theorem give
\begin{equation}\label{eq:ma9}
 \frac{U(j,L)^2}{C\sqrt{1+\min(j,L-j)}}\le \binom Lj\le U(j,L)^2 .
\end{equation}

\subsection{Fermionic weights and dephased purity}

For a matrix $Y$ of trace norm at most one put
$w_T=|\Tr(Y\gamma_T^*)|^2$ as in \eqref{eq:ma10}. Identify $A$ with
its $M$ coordinate indices.
Use the ordinary trace on the Hilbert space of operators, denoted $\Tr_{\rm op}$, and put
\[
 \lambda_j=\Tr_{\rm op} P_j D,\qquad
 W_{kj}=\E\|P_k D P_j\|_{\rm HS}^2 .
\]
The Hilbert--Schmidt norm here is of a map on the operator Hilbert space. By
Lemma~\ref{lem:res} and \eqref{eq:ma10},
\begin{equation}\label{eq:ma11}
 \lambda_j\le 2 U_j,\qquad \sum_k W_{kj}=\E\lambda_j,\quad
 \sum_j W_{kj}=\E\lambda_k.
\end{equation}
Indeed $\lambda_j$ is $1/d$ times the sum, over ordered pairs of eigenbasis vectors with the
same energy, of their squared grade-$j$ transition amplitudes summed over each grade basis.
There are at most $2d$ pairs. The identities use $D^2=D=D^*$.

Let $X=dY$. The law is invariant under independent sign flips and permutations of the
Majoranas. Distinct input monomials have different sign characters. Thus for a set of output
words $\mathcal I$ the expected sum of squared coefficients of $D X$ there is
\begin{equation}\label{eq:ma12}
 \sum_T w_T\sum_{S\in\mathcal I} b_{ST},
 \qquad b_{ST}=\E|\langle\gamma_S,D\gamma_T\rangle|^2.
\end{equation}
In particular $b_{ST}$ depends only on $|S|,|T|,|S\cap T|$. Taking all outputs and using
\eqref{eq:ma9}--\eqref{eq:ma11} gives, in the normalized operator Hilbert norm,
\begin{equation}\label{eq:ma13}
 \E\|DX\|^2
 \le\sum_j \frac{U_j}{\binom Nj}\,2U_j
 \le C(N+1)^{3/2}.
\end{equation}
For density matrices this is a bound on $d\,\E\Tr\bar\rho^2$.

\subsection{A summable tail for a prescribed cut}

Let $M\le\theta N$ for fixed $\theta<1$, and take $\mathcal I=\{S\subseteq A:|S|=k\}$ with
$k\ge1$. Denote \eqref{eq:ma12} by $q_k$. We claim
\begin{equation}\label{eq:ma14}
 q_k\le C_\theta e^{-\delta_\theta k}
 \sum_{j=0}^N \frac{(1+\ell_j)^2}{U_j}W_{kj}.
\end{equation}
For a fixed $j$ let $T'$ be $T$ or its complement so that $|T'|=\ell=\ell_j$. For fixed $T$
the full weight of outputs of length $k$ is $W_{kj}/\binom Nj$. When it is positive, sample $S$ with probabilities proportional to
these weights. First choose $r=|S\cap T'|$ with some
distribution, then independently choose uniform subsets of sizes $r,k-r$ inside $T'$ and
outside it. With $u=|A\cap T'|$ the probability of $S\subseteq A$ is at most
\begin{equation}\label{eq:ma15}
 (u/\ell)^r\,((M-u)/(N-\ell))^{k-r}
\end{equation}
with zero exponents giving one. The conditional sampling keeps the correlation with $T$.

Choose $\eta>0$ small enough that $\theta/(1-\eta)<1$. If $\ell\le\eta k$, the second factor
of \eqref{eq:ma15} gives exponential decay in $k$, and \eqref{eq:ma10} bounds the sum of
weights $w_T$ by $U_j$. Otherwise fix $\theta'=(1+\theta)/2<1$. Unless one of the two
proportions in \eqref{eq:ma15} exceeds $\theta'$, \eqref{eq:ma15} gives at most $(\theta')^k$.
For the exceptional $u$ let
\[
 p_u=\frac{\binom M u\binom{N-M}{\ell-u}}{\binom N\ell}.
\]
For a uniform $\ell$-set either upper deviation has probability at most $\exp(-c_\theta\ell)$,
using also $N-\ell\ge\ell$ for the complementary set. For instance the moment generating
function for the count in a sample of size $s$ without replacement is bounded for $t>0$ by
$(1+\theta(e^t-1))^s$, by expanding the product of inclusion tests and bounding probabilities
for selected positions by powers of $\theta$. Chernoff's bound proves the estimate. For each
exceptional $u$ the sum of the actual $w_T$ at that count is at most
\[
 U(u,M)U(\ell-u,N-M)
 \le C(1+\ell)^{1/2} U_j\sqrt{p_u},
\]
by \eqref{eq:ma9}--\eqref{eq:ma10}, including the complement version. Sum at most $\ell+1$
such terms and use $\ell>\eta k$. Multiplying by the full output weight and using
\eqref{eq:ma9} again proves \eqref{eq:ma14}.

The sum in \eqref{eq:ma14} is $O((1+k)^3)$. For $\ell_j\le k$ use $W_{kj}\le2U_j$. For
$\ell_j>k$ use the row sum in \eqref{eq:ma11} and
\[
 \sup_{s\le l\le N/2}\frac{(1+l)^2}{U_l}\le
 C\frac{(1+s)^2}{U_s}.
\]
This last inequality follows by differentiating the logarithm on $5\le l\le N/3$ (derivative
$2/(1+l)-\tfrac12\log((N-l)/l)\le0$), and using monotonicity of $U_l$ and bounded polynomial
ratios on the initial and final remaining intervals. Thus the bound on $q_k$ is summable
uniformly in $N$.

\subsection{Disappearance at a fixed positive grade}

For fixed $k\ge1$, the terms with $\ell_j>k$ in \eqref{eq:ma14} cost
$O_k(U_k/U_{k+1})=O_k(N^{-1/2})$ by the same row argument. For the other terms note
\begin{equation}\label{eq:ma16}
 W_{kj}\le r_k+2 U_j\,\E s_{r_k+1}(DP_k)^2.
\end{equation}
In $P_k D P_j=(P_k D)(D P_j)$ separate the first factor into its first $r_k$ singular
directions and their orthogonal remainder. The first part contributes at most $r_k$ since both
factors are contractions, the other at most $s_{r_k+1}^2\lambda_j$. The expectation in
\eqref{eq:ma16} tends to zero by Proposition~\ref{prop:grade} and boundedness. For fixed
positive $\ell_j\le k$, $U_j\to\infty$. Grades zero and $N$ give no contribution, because
identity and parity are conserved exactly. Thus $q_k\to0$.

Dominated summation now gives $\sum_{k\ge1}q_k\to0$. For $Y=\rho$, the sum equals
$\E(a\Tr\bar\rho_A^2-1)$ by the local orthonormal Majorana basis. For the commutant $B$, even
words on the remaining indices already commute with $A$, and odd words must be multiplied by
parity of $A$. Equivalently conjugate the remaining Majorana algebra by $\exp(i\pi\Pi/4)$
where $\Pi$ is full Hermitian parity. Under this conjugation each remaining $\gamma_j$ is sent to $i\Pi\gamma_j$, which commutes
with $A$. These generate the whole commutant by dimension. The
conjugation commutes with $H$ and can be absorbed into the deterministic input. This proves
part 3 of Theorem~\ref{th:page}.

\section{Dynamics below half and energy matching}\label{sec:ma7}

First take a pure input $\psi$. Let $v_\alpha=E_\alpha\psi$, $p_\alpha=\|v_\alpha\|^2$, and
let $\sigma_\alpha$ be the normalized projector on $v_\alpha$ when nonzero. Then
$\bar\rho=\sum_\alpha|v_\alpha\rangle\langle v_\alpha|$ and $\sum p_\alpha^2=\Tr\bar\rho^2$.
By the fourth phase moments in Lemma~\ref{lem:res},
\begin{equation}\label{eq:ma17}
 \overline{\Tr\rho_A(t)^2}
 = \Tr\bar\rho_A^2+\Tr\bar\rho_B^2
 -\sum_\alpha p_\alpha^2\Tr\sigma_{\alpha,A}^2.
\end{equation}
To see this, express purity as the expectation of the swap of the first factors on two copies.
Surviving terms pair the two positive frequencies with the two negative ones. Pairing straight
gives the first term, pairing crossed adds full swap and gives the second, and the common
all-equal terms have been counted twice.

For $m\le n/2$ the expectation of the last term times $a$ is $O((N+1)^{3/2}/b)$ by
\eqref{eq:ma13}. Part 3 of Theorem~\ref{th:page} gives control of the first term and, when $m\ge n/4$, also of the
second. For $m<n/4$, use $b\Tr\bar\rho_B^2\le d\Tr\bar\rho^2$ by normalized partial-trace
contraction, multiplied by the exponentially small $a/b$. Therefore
\begin{equation}\label{eq:ma18}
 \E\,\overline{a\Tr\rho_A(t)^2}
 =1+c+o(1),\qquad c=a/b.
\end{equation}
In particular if $c\to0$ the nonnegative excess vanishes in mean. All estimates were uniform
in the deterministic input, so convexity gives this latter conclusion for mixed states too.
For a density matrix $R$ of size $a$,
\[
 \|R-I/a\|_1^2\le a\Tr R^2-1,\qquad
 0\le\log a-S(R)\le\log(a\Tr R^2)\le a\Tr R^2-1.
\]
This proves the infinite-temperature and entropy assertions below half.

To verify that the thermal reference is indeed the Gibbs state with matching energy, put
$Y_0=H/\sqrt N$, $u=\Tr(\rho Y_0)$. By \eqref{eq:ma10} and independence $\E u^2\le
N^{-4}U_4=O(N^{-2})$. Also $\tau Y_0^2\to1/24$ in probability by the independent sum of
squares, and $\E\tau Y_0^4=O(1)$ by the three Wick pairings and the unit norm of the words.
For any prescribed high probability we may thus bound the second moment below by a positive
constant and the fourth above by a constant. A fixed truncation to $|Y_0|\le R$ then retains a
positive second moment on that event. The function $g(t)=\log\tau e^{tY_0}$ has
$g(0)=g'(0)=0$, and $g(\pm1)$ bounded below by a positive constant, by $e^x\ge1+x+c_R x^2
1_{|x|\le R}$. Convexity now gives a solution of $g'(t)=u$ in $[-1,1]$ with probability
tending to one (the exceptional probability above was arbitrary). For
$\sigma=e^{tY_0}/\Tr e^{tY_0}$ the relative entropy to $I/d$ is $tu-g(t)\le|u|$. Pinsker and
partial trace give the desired convergence also in mean by boundedness of trace distance. Here
the matching inverse temperature can have either sign, as appropriate for a bounded spectrum. Endpoint states if needed are interpreted by limits.

It remains to identify what happens when $c$ does not tend to zero. The excess in \eqref{eq:ma18} could in principle come
from a vanishing fraction of the spectrum. We resolve this by computing
the full limiting empirical measure.

\section{Singular values of a sum with random phases}\label{sec:ma8}

The covariance norm of a Gaussian matrix series and comparison with
independent non-Gaussian summands are central in \cite{BBH,BvH}.
We give a fixed-moment proof adapted to our setting. It allows the
row and column covariances to converge only in normalized Frobenius
norm, after truncation. It also allows phases that reproduce each
fixed collection of moments once the system is large enough. In this section $a,b$ tend to
infinity with $a/b\to c_0\in(0,1]$. Put $D_0=a+b$ and use ordinary unnormalized matrix
Frobenius norm $\|\cdot\|_F$. For a matrix of size $D_0$ write $\|M\|_{2,\rm
av}=\|M\|_F/\sqrt{D_0}$.

\begin{lemma}[Phase sums]\label{lem:phase} Let $X_\alpha$ be deterministic complex $a\times b$
matrices. Suppose
\[
 A_0=\sum X_\alpha X_\alpha^*,\qquad B_0=\sum X_\alpha^* X_\alpha
\]
have bounded operator norm, with
\[
 \|A_0-I\|_F+\|B_0-c_0 I\|_F=o(\sqrt{D_0}).
\]
If for some fixed $\kappa>0$
\begin{equation}\label{eq:ma19}
 \left\|\sum_\alpha |\operatorname{vec} X_\alpha\rangle
 \langle\operatorname{vec} X_\alpha|\right\|
 \le D_0^{-\kappa},
\end{equation}
then for independent uniform unit phases $z_\alpha$, $X=\sum z_\alpha X_\alpha$ has empirical
eigenvalue law of $XX^*$ tending weakly in probability to $\pi_{c_0}$. The same holds for any
phases whose joint moments of each fixed degree agree with these for all sufficiently large
sizes.

\end{lemma}

\begin{proof} We use the Hermitian linearization
\[
 Y=\begin{pmatrix}0&X\\X^*&0\end{pmatrix}.
\]
First let the $z_\alpha$ be independent complex standard Gaussians (real and imaginary parts
of variance $1/2$). Write $Y=\sum_i g_i H_i$ for independent standard real Gaussians and
Hermitian $H_i$, two terms per $\alpha$. Define
\[
 \mathcal S(M)=\sum_i H_i M H_i,\qquad
 v^2=\left\|\sum_i|\operatorname{vec}H_i\rangle
 \langle\operatorname{vec}H_i|\right\|.
\]
Then $\mathcal S(I)=\operatorname{diag}(A_0,B_0)$ has norm bounded by a constant $C$, and
$v^2\le D_0^{-\kappa}$ since in the two orientations of the off-diagonal blocks the two real
coordinates cancel the cross terms, leaving \eqref{eq:ma19} and its conjugate up to
permutation. The map $\mathcal S$ has norm at most $C$ on Frobenius space by Cauchy--Schwarz
on $\sum_i\Tr M^*H_i N H_i$. Moreover
\begin{equation}\label{eq:ma20}
 \|\mathcal S\|_{\rm HS}^2
 = \left\|\sum_i |\operatorname{vec}H_i\rangle
 \langle\operatorname{vec}H_i|\right\|_F^2
 \le C D_0 v^2,
\end{equation}
since the two arrays differ only by a rearrangement of four indices and the positive
covariance has trace at most $C D_0$.

For fixed powers $l$, $\E_g\|Y\|^l\le D_0^{o(1)}$. This notation denotes a bound by every
positive power for large size. Indeed Gaussian integration by parts gives
$\E_g\Tr Y^{2s}\le D_0 C^s(2s-1)!!$.
For each derivative term $\sum_i\Tr H_i Y^h H_i Y^{2s-2-h}$, diagonalize $Y$ and bound products
of absolute eigenvalue powers by the weighted arithmetic mean of the $(2s-2)$-powers, using
$\sum H_i^2\le CI$ (the case $s=1$ is direct). Iterate, then take $s$ arbitrarily large
compared with $l$.

For fixed $h\ge1$, Gaussian Poincaré applied entrywise gives
\begin{equation}\label{eq:ma21}
 \E_g\|\mathcal S(Y^h-\E_gY^h)\|_F^2
 \le h\sum_{j=0}^{h-1}\E_g
 \sum_i\|\mathcal S(Y^j H_i Y^{h-1-j})\|_F^2
 \le h^2 v^2\|\mathcal S\|_{\rm HS}^2\E_g\|Y\|^{2h-2}.
\end{equation}
For the second inequality sum squared images of the $H_i$ under the indicated linear map using
their covariance bounded by $v^2 I$. Left and right multiplication have the stated operator
norm bound on Frobenius space. Poincaré for the polynomials used here also follows by
expanding in normalized product Hermite polynomials, since the sum of derivative norms squared
weights each squared coefficient by its total degree.

Writing $M_l=\E_gY^l$, integration by parts and \eqref{eq:ma20}--\eqref{eq:ma21} give
\begin{equation}\label{eq:ma22}
 M_l=\sum_{h=0}^{l-2}\mathcal S(M_h)M_{l-2-h}+o_{2,\rm av}(1)
 \quad(l\ge2),\qquad M_0=I,\quad M_1=0.
\end{equation}
Indeed before factorization the terms are $\E_g[\mathcal S(Y^h)Y^{l-2-h}]$. Equation \eqref{eq:ma21},
Cauchy--Schwarz and the subpower bounds give normalized errors at most $v^2 D_0^{o(1)}$. In
iterating \eqref{eq:ma22} we can use qualitative convergence of $A_0,B_0$ because for
every fixed $l$ the matrices $M_l$ are \emph{bounded in operator norm}. One way to see this is
Wick expansion. For a pairing of the $l$ ordered positions, start with a unit vector and apply
factors from right to left. On first meeting an index use the column map $x\mapsto\sum_i H_i
x\otimes e_i$ of norm at most $\sqrt C$, keeping that label in an auxiliary tensor position.
On second meeting it, permute the label to the front of the auxiliary positions and apply the
adjoint row map there. This evaluates the paired sum, of norm at most $C^{l/2}$, with the
other labels carried by identities. There are only $(l-1)!!$ pairings for even $l$.

Odd moments vanish. For even $l=2s$, \eqref{eq:ma22} gives in normalized Frobenius norm a
block scalar $\operatorname{diag}(u_s I_a,w_s I_b)$ up to $o(1)$, where
\[
 u_0=w_0=1,\qquad
 u_s=\sum_{j=0}^{s-1}w_j u_{s-1-j},\qquad
 w_s=c_0\sum_{j=0}^{s-1}u_j w_{s-1-j}.
\]
Here $\mathcal S(\operatorname{diag}(u I,w I))=\operatorname{diag}(w A_0,u B_0)$. Thus
$w_s=c_0 u_s$ for $s>0$ and $U(z)=\sum u_s z^s$ satisfies
$U=1+z U(1-c_0+c_0 U)$.
To identify these as the moments of $\pi_{c_0}$, note that solving the quadratic with $U(0)=1$ gives for $U(1/z)/z$
the Cauchy transform
\[
 \frac{z+c_0-1-\sqrt{(z-x_-)(z-x_+)}}{2c_0z}
\]
with square root asymptotic to $z$. Its jump gives the displayed density and there is no pole
mass at zero. The normalized traces of $Y^l$ concentrate, since Gaussian Poincaré bounds their
variance by $l^2 v^2 D_0^{-2}\E_g\|Y^{l-1}\|_F^2$. For even positive $l=2s$ these traces equal
$2\Tr(XX^*)^s/D_0$.

Finally replace the independent complex Gaussians by circle variables one at a time. The same
subpower bounds on fixed moments of the norm apply to any mixed sum, even with one term omitted.
To see this, condition on the circle phases, insert independent Gaussian radii divided by their mean, and
use Jensen. The resulting Gaussian coefficients have variance scaled by at most a constant.
Expand a normalized trace of a fixed power or the product of two such traces in the omitted
term
\[
 W_\alpha=\begin{pmatrix}0&z_\alpha X_\alpha\\
 \bar z_\alpha X_\alpha^*&0\end{pmatrix}.
\]
Terms of degree below three in this variable match. For degree $j\ge3$ bound two of its
occurrences in Frobenius norm and the others in operator norm. In one normalized trace the
resulting factor is at most
\[
 C_j |z_\alpha|^j\,\frac{\|X_\alpha\|_F^2}{D_0}\,
 \|X_\alpha\|^{j-2}
\]
times powers of the remaining-sum norm, by trace Cauchy--Schwarz. For two traces use the same
bound if two occurrences lie in one trace, bounding the other trace by operator norms. There
are boundedly many words for fixed powers. Since $\sum\|X_\alpha\|_F^2=\Tr A_0=O(D_0)$ and
$\max\|X_\alpha\|\le\max\|X_\alpha\|_F\le D_0^{-\kappa/2}$, the total replacement cost is
$o(1)$. Thus all fixed normalized moments converge in probability, using their first and
second moments only. This also proves the assertion for matching phase moments. The method of
moments applies since the limit is compactly supported (equivalently pass to a subsequence
with almost sure convergence of every moment and use tightness and moment
determinacy).\end{proof}

\section{The balanced window and the Page term}\label{sec:ma9}

Take any subsequence with $c\to c_0>0$, $m\le n/2$. Write the vectors $v_\alpha$ as $a\times
b$ matrices $V_\alpha$ in product bases, and let $X_\alpha^{(0)}=\sqrt a V_\alpha$. Then
$a\rho_A(t)=XX^*$ with $X=\sum e^{-ith_\alpha} X_\alpha^{(0)}$. The two covariance sums in
Lemma~\ref{lem:phase} before truncation are $a\bar\rho_A$ and $a\bar\rho_B^{\mathsf T}$. By
part 3 they differ from $I_a$ and $c I_b$ by $o(\sqrt{D_0})$ in Frobenius norm in probability.
We explain why this suffices despite possible outliers.

\begin{enumerate}
\item Discard all indices with $p_\alpha>d^{-3/4}$. Their total mass is at most
$d^{3/4}\Tr\bar\rho^2=o(1)$ in mean by \eqref{eq:ma13}. The surviving vectorized matrices were
orthogonal, so their covariance in \eqref{eq:ma19} is bounded in norm by $a d^{-3/4}$.
\item Multiply the remaining matrices on the left and right by the spectral projections of the
respective \emph{original} covariance sums onto $[0,2]$. This two-sided compression is an
orthogonal projection on vectorized matrices, so the \eqref{eq:ma19} bound persists, at most
$D_0^{-\kappa}$ for some $\kappa>0$ since $a,b$ are comparable. The two new covariance sums
are bounded by twice the identity. For example, removing indices and compressing on the right only
decreases the first sum in positive order before compression on the left. The normalized trace
mass lost from each original projection is $o(1)$ in probability by the squared Frobenius
estimates, since the scalar targets are at most one. More explicitly, the sum of squared
Frobenius norms of the discarded matrices plus the discarded parts of the others, divided by
$a$, is bounded by the removed $p$-mass plus $1/a$ times the two original covariance traces on
the bad subspaces. This is $o(1)$. The compressed original covariance sums retain the
normalized Frobenius limit, and subtracting any of their positive losses of trace $o(a)$
preserves this limit since their norm is now at most two.

\end{enumerate}

The retained matrices meet Lemma~\ref{lem:phase} in probability. Conditional on $H$, the time
law has the required fixed moments by Lemma~\ref{lem:res}. Thus their phase sum has the
claimed squared-singular-value limit in joint probability. Formally every subsequence admits a
further one along which the deterministic covariance conditions hold almost surely, and
Lemma~\ref{lem:phase} then applies conditionally. The discarded phase sum has squared
Frobenius norm divided by $a$ tending to zero in probability, by second phase moments and the
mass estimate. Consequently replacing the retained sum by $X$ does not change the weak limit.
For example
\[
 \frac1a\|XX^*-X'X'^*\|_1\le
 \frac1a\|X-X'\|_F(\|X\|_F+\|X'\|_F)=o_{\mathbb P}(1)
\]
for the retained sum $X'$, since $\|X\|_F=\sqrt a$. Use the trace-norm eigenvalue variation
bound for Lipschitz tests. If $c\to0$ the weak limit is already $\delta_1$ by \eqref{eq:ma18}.
This establishes the statement with varying $c$ by subsequences.

To pass to unbounded tests, write $\mu_t$ for the empirical measure. By \eqref{eq:ma18} its
second moment has expectation tending to $1+c_0$ along each convergent subsequence, equal to
the second moment of the limit. Weak convergence applied to $\min(x^2,R)$ for $R>16$ thus
leaves a remainder tending to zero in mean. This gives $L^1$ convergence of the second moments
and also of the integrals of $x\log x$ (set $0\log0=0$) and $|x-1|$. Finally
\[
 \int x\log x\, d\pi_c(x)
 =\frac2\pi\int_0^\pi\!\sin^2 t\,
 \log(1+c-2\sqrt c\cos t)\,dt
 =\frac c2 .
\]
For $c<1$ expand the logarithm as $-2\sum_{j\ge1}c^{j/2}\cos(jt)/j$. Only $j=2$ survives. At
one use the integrable endpoint limit, and at zero the formula is immediate. These are exactly
the entropy and trace norm assertions. The positive trace-norm limit when $c_0>0$, and the
rank argument above half, give the necessity assertion, also for the matching Gibbs marginal
by Section~\ref{sec:ma7}. This completes the proof of Theorem~\ref{th:page}. \hfill$\Box$

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\phantomsection

\end{document}